\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Any counterexample to Frankl's conjecture has at least 601 sets and 16 elements},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\BB}{\mathcal B}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\repo}[2]{\href{https://github.com/long-mathematics/frankl-union-closed-sets/tree/18258f3fbf294ec1a6cb84071dc7559620c16998/#1}{#2}}
\newcommand{\code}[2]{\href{https://github.com/long-mathematics/frankl-union-closed-sets/blob/18258f3fbf294ec1a6cb84071dc7559620c16998/research/finite521/#1}{#2}}
\title{Any counterexample to Frankl's conjecture\\has at least 601 sets and 16 elements}
\author{Christopher D. Long}
\date{16 December 2026\\Revised 26 December 2026}
\newcommand{\stage}[2]{\href{https://github.com/long-mathematics/frankl-union-closed-sets/tree/5bacb24ef68849495be2122952ee679bb4f17bf5/research/#1}{#2}}
\newcommand{\fifteen}[2]{\href{https://github.com/long-mathematics/frankl-union-closed-sets/tree/7ceeb46451867e7c180c6c7b59b35041cdd374cb/#1}{#2}}
\newcommand{\proofnote}[2]{\href{https://github.com/long-mathematics/frankl-union-closed-sets/blob/7ceeb46451867e7c180c6c7b59b35041cdd374cb/#1}{#2}}
\newcommand{\reduction}[2]{\fifteen{research/fifteen/reductions/#1}{#2}}
\newcommand{\paired}[2]{\proofnote{research/finite601/paired/#1}{#2}}
\newcommand{\prior}[2]{\fifteen{research/finite551/#1}{#2}}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\maketitle
\begin{abstract}
We prove that every counterexample to Frankl's union-closed sets conjecture has at least 601 members and at least 16 distinct nonzero incidence columns. In particular, every union-closed family on at most 15 points with nonempty union has a point in at least half its members. The computer-assisted proof compares the entropy of a random member with that of the union of two independent copies. On 15 points we use ordered pairs of members to estimate how far the distribution of the union is from uniform and how often earlier coordinates force a later coordinate to be absent. A smallest counterexample on at most 15 points would have odd size between 601 and 1415. Seven integer certificates exclude all 408 possibilities.
\end{abstract}

\section{Two bounds for a counterexample}
Let $\F$ be a finite family of distinct finite sets with nonempty union.
It is \emph{union-closed} if $A\cup B\in\F$ for all $A,B\in\F$.
Write $m=|\F|$, counting the empty set when present. The degree of a
point is the number of members containing it. Frankl's conjecture asks
whether some point has degree at least $m/2$ in every such union-closed
family. We call a family violating this assertion a counterexample.

Write $n$ for the number of distinct nonzero incidence columns.
Two points have the same column if they occur in exactly the same
members. Keeping one point from each nonzero column class preserves
$m$, union closure and the degrees of the representatives. Indeed each
original member is recovered by expanding the classes it contains.

\begin{theorem}[Computer-assisted]\label{main}
Every counterexample to Frankl's conjecture has at least $601$ members.
\end{theorem}

\begin{theorem}[Computer-assisted]\label{points}
Every counterexample to Frankl's conjecture has at least $16$ distinct
nonzero incidence columns. In particular its union has at least $16$ elements.
\end{theorem}

The \href{https://hexagonmath.org/2612.01184v9}{previous version}
proved Theorem~\ref{main}. We retain its argument in
Sections~\ref{red}--\ref{endcheck}. It treats a smallest
counterexample on any ground, biasing the sampling distribution
towards members of small weight and choosing up to seven points
to reveal last.

For Theorem~\ref{points} we minimize only among counterexamples
on at most fifteen points. Theorem~\ref{main} and recursive
deletion give $601\le m\le1415$ for this minimum. We now sample
uniformly. In Sections~\mbox{\ref{ground}--\ref{coverage}} we exclude
this interval by using the same pair counts in upper and lower bounds
on the entropy of the union. The
\fifteen{research/fifteen}{verification guide} lists the checks.

\paragraph{Earlier bounds and inputs.}
Lo Faro \cite{lo} and Roberts and Simpson \cite{rs} proved $m\ge4q_0-1$,
where $q_0$ denotes the smallest ground size of any counterexample.
Peng \cite{peng}, Correia \cite{correia} and Astronage \cite{asaka}
give computations through 62, 66 and 68 members, respectively.

Both proofs use the fourteen-point theorem, which gives $n\ge15$. Koňařík
\cite[Theorem 2.7.1]{thesis} states it as joint work with Chrastinová,
Kabela and Teska. See also Koňařík and Teska \cite{czech}. Our
\repo{entropy/finite/fourteen/audit}{audit of the reductions} and
\repo{entropy/finite/fourteen}{verification guide} use Astronage's
separate proof packages \cite{asaka}, the twelve-point theorem
\cite{twelve} and local Frankl-completeness results \cite{pw}.
The entropy argument builds on Gilmer \cite{gilmer} and uses
Chase and Lovett \cite[Corollary 3.2]{cl}.

\begin{corollary}\label{degree}
In any counterexample the third-largest degree $d_3$ among distinct
nonzero columns is at least $300$. If $d_3<0.45m$, then $m\ge667$.
\end{corollary}
\begin{proof}
Order the degrees $d_1\ge d_2\ge d_3\ge\cdots$ and put $c=d_3$.
While a degree exceeds $c$, choose such a point and delete a member
minimal among those containing it. A union representation by two
retained members would require a proper subset containing that point,
so closure survives. The total excess above $c$ decreases by at least
one per deletion. Since $d_1+d_2<m$, at least
\[
 m-(d_1-c)-(d_2-c)\ge2c+1
\]
members remain when all degrees are at most $c$. Delete inclusion-minimal
members until exactly $2c+1$ remain. Their union is nonempty since
$c\ge1$, and they still form a counterexample. Theorem~\ref{main}
gives $2c+1\ge601$. The second assertion follows from $m>300/0.45$.
\end{proof}
In particular a counterexample of size $601$ would have at least three columns
of degree exactly $300$. Norton and Sarvate \cite{ns} proved a result
on three maximum degrees for a smallest counterexample under their
convention of nonempty members.

\section{Omissions and pairs in a smallest counterexample}\label{red}
Suppose there is a counterexample with $m\le600$. Minimize $m$, then
the size of the union. All columns are distinct. Deleting an
inclusion-minimal member preserves closure and retains the top, since
a failure requires more than two members. If $m$ were even, integrality
would preserve strict failure after this deletion \cite{sr}. Thus
$m=2n_0+1\le599$, and every degree is at most $n_0$. Replacing a
minimal member by the empty set if necessary preserves size, failure
and the top. The resulting family is still minimal in both senses.

There is no singleton member, since adjoining its point would inject
the members missing it into those containing it. Nor is there a pair
member. Adjoining it would inject members containing neither point
into those containing both, making the sum of their degrees at least $m$.

Write $\Omega=\bigcup\F$ and let $M_i$ be the union of all members
missing $i$. It belongs to $\F$, is proper and is nonempty since
at least $n_0+1$ distinct members miss $i$. It misses precisely the
points whose columns are contained in column $i$. Thus the $M_i$ are
distinct. A maximal column under inclusion occurs in all these members
except its own, and also in $\Omega$. Consequently
\[
 15\le n\le n_0,\qquad 31\le m\le599.
\]
For nonnegative weights $w_i$ of sum one supported on maximal columns,
write $S(A)=\sum_{i\in A}w_i$. Then $S(M_i)=1-w_i$ even if $w_i=0$.
Mark all $\ell=n$ members $M_i$. We have
\begin{equation}\label{marks}
 \sum_{i\in\Omega}(1-S(M_i))\le1.
\end{equation}

An edge in direction $i$ is a pair $A,A\cup\{i\}$ of members with
$i\notin A$. We include the \repo{entropy/finite/rank-entropy}{directional
argument} to specify the minimality needed here.
\begin{lemma}\label{five}
In every direction $i$ there are at least five edges, one of them
with lower endpoint $M_i$.
\end{lemma}
\begin{proof}
Let $P_i$ be the set of lower endpoints, $r_i=|P_i|$,
$j_z=|\{A\in P_i:z\in A\}|$, $\delta_z=n_0-\deg(z)$ and
$d=\min_{z\ne i}(\delta_z+j_z)$. Forgetting $i$ gives a union-closed
family of size $m-r_i$ and maximum degree $n_0-d$. Every union-closed
subfamily of this projection with nonempty union satisfies Frankl by
minimality, even if the projection lost no members. Thus $r_i\ge2d+1$.
Joining both endpoints of an edge to $M_i$ gives $M_i\in P_i$.
If $j_z=0$, then $z$ is absent from $M_i$ and from all $r_i$ upper
endpoints. Hence $\delta_z\ge\delta_i+r_i>d$.

Suppose a minimizer $z$ has $j_z=1$. Then $d=\delta_z+1$, and the
only lower endpoint containing $z$ is $M_i$. Let $\mathcal D$ consist
of members containing $z$ strictly inside $M_i$. At least $r_i-1$
members through $i$ miss $z$. Subtracting the possible occurrences
through $i$ and the one in $M_i$ gives
\[
 |\mathcal D|\ge r_i-2+\delta_i-\delta_z\ge r_i-2d.
\]
For $A\in\mathcal D$ and $B\in P_i$, joining $A$ to both endpoints
over $B$ shows that $A\cup B=M_i$. Thus every $y\ne i$ with
$\delta_y+j_y<r_i$ belongs to every such $A$. Indeed $y\in M_i$ by
the zero case and some $B\in P_i$ misses $y$.

Delete the first $r_i-2d$ members of $\mathcal D$ in increasing size
from the projection. No projected subset of a deleted $A$ can lift to
a member containing $i$, since taking its union with $A$ would give an
edge over $A$. A representation of $A$ by two proper projected subsets
would therefore use a smaller member of $\mathcal D$ already deleted.
Closure and the projected top survive. The remaining size is
$2(n_0-r_i+d)+1$. Points with $\delta_y+j_y<r_i$ lost $r_i-2d$
occurrences and the others already had degree at most $n_0-r_i$.
This contradicts minimality. Hence every minimizer has $j_z\ge2$,
so $d\ge2$ and $r_i\ge5$.
\end{proof}

\begin{lemma}\label{shape}
If $r_i=5$, the lower endpoints have order
$L_0\subsetneq N_0\subsetneq B_0,C_0\subsetneq M_i$, where
$B_0,C_0$ are incomparable and $B_0\cup C_0=M_i$.
\end{lemma}
\begin{proof}
We follow the \repo{research/full-conjecture/projection}{five-edge argument}.
Let $Q_i$ consist of the members missing $i$. Joining any of them
to a base in $P_i$ gives another base, by joining to both endpoints.
Every projected subset of a row in $Q_i\setminus P_i$ lifts only
without $i$, by the same argument as in Lemma~\ref{five}.

Now $d=2$. Every minimizer $y$ has degree $n_0$ and occurs on just
two bases $B_y,M_i$. At least three members through $i$ miss $y$,
so at least three members in $Q_i$ contain $y$. Some row
$A\in Q_i\setminus P_i$ through $y$ misses a minimizer $z$.
Otherwise delete the smallest such row through $y$ from the projection.
Closure survives since a proper projected subset through $y$ would
itself be such a row. The remaining $2n_0-5$ rows have maximum degree
at most $n_0-3$, a contradiction.

Joining $A$ to any base missing $z$ gives $B_y$, since the result
contains $y$ and misses $z\in M_i$. Thus $A\subseteq B_y$ and
$z\notin B_y$. In particular $B_y,B_z$ are distinct and incomparable.
Every base other than $M_i,B_z$ misses $z$ and hence lies in $B_y$.
Applying the argument to $z$ gives a minimizer missed by $B_z$
and shows that all but one of the other proper bases lie in $B_z$.
That exception must be $B_y$. Their union is $M_i$ since it contains
both minimizers. The two remaining bases lie in their intersection
and are comparable since their union is again one of the two.
\end{proof}

\section{A distribution on members and the entropy of a union}\label{law}
Use natural logarithms, with $0\log0=0$. Let $U$ be uniform on $\F$.
For $L=1.78$, $K=3.27$ and $F(s)=\exp(-Ls-Ks^2)$, minimize
\[
 \E_U\int_{S(A)}^1 F(t)\,dt
\]
over the compact simplex of weights on maximal columns. At a minimum set
\[
 h=\E_U F(S),\qquad \nu(A)=\frac{F(S(A))}{mh},\qquad
 p=\E_\nu S,\quad W=\E_\nu S^2,\quad q=1-p.
\]
The directional derivative towards the vertex at $i$ is
$h(p-\Pr_\nu(i\in A))\ge0$. Every column is contained in a maximal
one, so all marginals are at most $p$. Their weighted average is $p$,
hence every \emph{active} column (one with $w_i>0$) has marginal $p$.
Since $F$ is decreasing, $\Cov_U(S,F(S))\le0$. Thus
$p\le\E_U S\le n_0/m<1/2$. Also $p^2\le W\le p$ and
$h\ge\E_U e^{-(L+K)S}\ge e^{-(L+K)/2}>0.07$ by Jensen's inequality.
The input entropy is
\begin{equation}\label{input}
 H(\nu)=\log(mh)+Lp+KW.
\end{equation}

Choose $X,Y$ independently with law $\nu$ and write $Z=X\cup Y$.
Set $\phi=(1+\sqrt5)/2$, $\lambda=\phi q$ and define the gains
\[
 G=H(Z)-\lambda H(\nu),\qquad
 G_I=H(Z_I)-\lambda H(X_I)
\]
for a list $I$ of coordinates. Repetition has no effect. In any order
of the coordinates every increment of this gain is nonnegative.
Indeed, given both input histories, the conditional absence probability
of the next output bit is the product of the two conditional input
absence probabilities $a,b$. These are independent, identically
distributed and of mean at least $q$. For binary entropy
$H_2(x)=-x\log x-(1-x)\log(1-x)$,
Chase and Lovett \cite[Corollary 3.2]{cl} give
\begin{equation}\label{cl}
 H_2(ab)\ge\tfrac{\phi}{2}\bigl(aH_2(b)+bH_2(a)\bigr).
\end{equation}
Averaging the right side gives at least $\lambda$ times the corresponding
conditional input entropy. Conditioning on the output history alone
can only raise the conditional output entropy. Reading $I$ first gives
$0\le G_I\le G$.

\subsection{Disagreement and the second moment}
For active indices put $A_i=\{i\in X\}$ and
$d_{ij}=\Pr(A_i\triangle A_j)/2=p-\Pr(A_i\cap A_j)$.
Let $D=\max d_{ij}$ and $T=d_{ij}$ for independent indices with law
$w$, allowing repeats. Write $\mu=p-W$. Then
\begin{equation}\label{mom}
 \E T=\mu,\qquad \E S(Z)=2p-p^2,\qquad
 \E S(Z)^2=p^2+2qW+\E T^2 .
\end{equation}
Indeed the joint output presence probability is $1-2q^2+(q-d_{ij})^2$.
Averaging over the two indices gives the last identity. Always
$\E T^2\le D\mu$. A pair at distance $d$ gives gain
\begin{equation}\label{pair}
 g(p,d)=H(a,q^2-a,q^2-a,1-2q^2+a)
             -\lambda H(q-d,d,d,p-d),\qquad a=(q-d)^2 ,
\end{equation}
where $H$ applied to a vector denotes its entropy. In particular
$G\ge g(p,D)$. The next step explains why it is useful to estimate
$G-B\E T^2$ as a whole.

\section{An upper bound from union closure}\label{price}
A comparison of $H(Z)$ with $\log m$ alone ignores the scores of
the available outputs. We assign a real value $P(s)$ to a member of
score $s$. A quadratic term uses \eqref{mom}. Exponential terms let
us account for how often low scores occur.

\begin{lemma}\label{markslemma}
For $b>0$, $d\ge0$ and real $\theta$,
\begin{equation}\label{poisson}
 \E e^{-bS(Z)}\ge
 2\theta\,\E e^{-dS(X)}-\theta^2\exp((b-d)^2/b).
\end{equation}
\end{lemma}
\begin{proof}
Independently of the inputs, draw $N\sim\operatorname{Poisson}(b)$ and sample $N$ indices independently with law $w$. Let $Q$ be the conditional probability
that $X$ avoids all sampled indices given the sample. The probability
that both inputs avoid them is $Q^2$. Put $R_d=e^{b-d}(d/b)^N$,
taking $0^0=1$. A fixed member of score $s$ avoids the sample with
probability $(1-s)^N$ conditional on $N$. The Poisson generating
function therefore gives
\[
 \E Q^2=\E e^{-bS(Z)},\qquad \E QR_d=\E e^{-dS(X)},\qquad
 \E R_d^2=e^{(b-d)^2/b}.
\]
Expand $\E(Q-\theta R_d)^2\ge0$.
\end{proof}

\begin{lemma}\label{power}
Put $u_s=1-s$, $u_A'=1-S(A)$ and $J_k=\binom{k}{2}$. For $k\ge2$,
\begin{equation}\label{avoid}
 \E (u_Z')^k\ge \bigl(\E (u_X')^k\bigr)^2+
 \frac{J_k}{n-1}\bigl(\E S(X)(u_X')^{k-1}\bigr)^2.
\end{equation}
\end{lemma}
\begin{proof}
For $e=(\sqrt{w_i})_i$ write
$(\sqrt{w_i}\,1_{i\notin A})_i=u_A'e+z_A$.
Then $z_A\perp e$ and $\|z_A\|^2=S(A)u_A'$.
In the expansion of $(u_X'u_Y'+\langle z_X,z_Y\rangle)^k$
the term of order $j$ in the inner product has expectation
$\binom{k}{j}\|\E (u_X')^{k-j}z_X^{\otimes j}\|^2$.
The sum is $\E (u_Z')^k$. Keep orders zero and two. The matrix
$\E (u_X')^{k-2}z_Xz_X^{\mathsf T}$ kills $e$, so its squared
Frobenius norm is at least its squared trace divided by $n-1$.
\end{proof}

For each test $j$ in \code{check.py}{\texttt{check.py}} define an
output function $P_j$, an input function $H_j$ and a cost $\xi_j$.
For the nineteen exponential tests $(b,100a,d)$ put
\[
 P_j(s)=e^{-bs},\qquad H_j(s)=a e^{-ds},\qquad
 \xi_j=a^2 e^{(b-d)^2/b}.
\]
For the twenty-eight power tests $(k,1000a,1000c')$ put
$T_k=J_k c'/14\le a$ and
\[
 P_j(s)=u_s^k,\quad H_j(s)=(a-T_k)u_s^k+T_k u_s^{k-1},\quad
 \xi_j=a^2+(n-1)J_k(c')^2/14^2 .
\]
In both cases $\E P_j(S(Z))\ge2h\E H_j(S(X))-h^2\xi_j$.
Use \eqref{poisson} with $\theta=ah$ or take tangents to the
two squares in \eqref{avoid} at $ah$ and $(n-1)c'h/14$.

For $B,t,r,\beta_j\ge0$ and real $c,A,z,u,v$, set
\begin{align*}
 P(s)&=c+As-Bs^2+\sum_j\beta_j P_j(s),\qquad Y_0(s)=e^{P(s)},\\
 J(s)&=Y_0(s)-ts-F(s)\left(z+us+vs^2+2\sum_j\beta_j H_j(s)\right),\\
 \Xi&=\sum_j\beta_j\xi_j.
\end{align*}
Let $c_0,c_2$ be upper bounds on $J(s)$ and $J(s)-r(1-s)$,
respectively, on $[0,1]$. Using the empty set, the top and the
$\ell=n$ members in \eqref{marks} separately gives
\begin{equation}\label{cap}
 \E_U J(S)+t\E_U S\le
 Q_m:=\frac{n_0t+(m-\ell-2)c_0+\ell c_2+J(0)+J(1)+r}{m}.
\end{equation}
Here $t\E_U S\le n_0t/m$. Denote the slack in \eqref{cap} by $D_J$.
Each mark contributes a nonnegative slack, so
\begin{equation}\label{credit}
 mD_J\ge c_2+rw_i-J(1-w_i).
\end{equation}

By closure $Z\in\F$. Write $\pi_A=\Pr(Z=A)$ and $u_A=Y_0(S(A))/m$.
For $a\ge0$, $u>0$ put $D(a,u)=a\log(a/u)-a+u\ge0$. Then
\[
 R:=\sum_{A\in\F}D(\pi_A,u_A)
   =\E_U Y_0(S)-1-H(Z)+\log m-\E P(S(Z)).
\]
We keep both nonnegative remainders in $G^\#=G+R+D_J$.

\begin{lemma}\label{masterlemma}
For every choice of the preceding parameters,
\begin{equation}\label{master}
\begin{aligned}
 &1+\lambda H(\nu)-\log m+c+A(2p-p^2)-B(p^2+2qW)-h^2\Xi\\
 &\hspace{26mm}{}+G^\#-B\E T^2
       \ \le\ h(z+up+vW)+Q_m .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Put $T_j=\E_U F(S)H_j(S)$. The tests in $\E P(S(Z))$ contribute
at least $2\sum_j\beta_j T_j-h^2\Xi$. By definition,
\[
 \E_U Y_0(S)=Q_m-D_J+h(z+up+vW)+2\sum_j\beta_j T_j .
\]
Substitute these expressions and \eqref{mom} into the identity for $R$.
The terms involving $T_j$ cancel.
\end{proof}

A certificate will give a strictly positive lower bound for the left
side of \eqref{master} minus the right side. The only part still
depending on the individual columns is $G^\#-B\E T^2$.
We first bound the moment using short lists of active columns.
Then we recover a further contribution from $G^\#$.

\section{Two comparisons on triples of columns}\label{tri}
Let $\Gamma$ be any common upper bound on $G_I$ for lists of one,
two or three active indices. We may always take $\Gamma=G^\#$.
Any uniform lower bound $\delta\ge0$ on $G^\#-G_I$ in
Section~\ref{last} lets us take $\Gamma=G^\#-\delta$.
In either case $\Gamma\ge0$ and
$\Gamma-B\E T^2\ge -BD\mu$ and the pair attaining $D$ improves this
to $g(p,D)-BD\mu$.

For the other tests fix an interval $[p_-,p_+]$ with $p_+<1/2$ and
put $V=p_+(1-p_+)$. We seek a bound of the form
\begin{equation}\label{goal}
 B\E T^2-\Gamma\le BC\mu+a(p),
\end{equation}
where $B,C>0$ and $a(p)$ is nonnegative and affine. The same $B$
occurs in \eqref{master}. We give two sufficient conditions. Both
involve only the joint laws of up to three bits, however many columns
are active.

\subsection{A comparison on a smaller support}
Put $f(d)=d(d-C)$, choose $k\ge0$ and set
$\alpha=BV/(2V+C+2k)$. Suppose
\begin{align}
 g(p,d)+a(p)&\ge Bf(d)/2 \quad\text{for pairs},\label{projpair}\\
 G_I+a(p)&\ge\alpha\bigl(k^2+\textstyle\sum_{j=1}^3 f(d_j)\bigr)
 \quad\text{for triples with all }d_j>C,\label{projthree}
\end{align}
where $d_j$ are the three pair distances. These tests imply \eqref{goal}.

To see this, maximize $M=\sum_{i,j}z_i z_j f(d_{ij})$ over probability
vectors on the active indices. Choose a maximizer with smallest support.
All distinct support distances exceed $C$. Otherwise redistributing
the mass on two indices at fixed total gives a convex quadratic with
an endpoint at least as good. Stationarity on the support and averaging
give $\sum_j z_j f(d_{ij})=M$ at each support index. Also
\[
 0\le\Var_\nu\Bigl(\sum_i z_i1_{A_i}\Bigr)
     =pq-\sum_{i,j}z_i z_j d_{ij}.
\]
The auxiliary weights change neither $\nu$ nor the $d_{ij}$.

For singleton support $M=0$. Otherwise let $d_*$ be a largest support
distance. We have $0<M\le(d_*-C)V$. If $2M\le f(d_*)$, then
\eqref{projpair} gives $\Gamma+a(p)\ge BM$. In the other case the sum
of the two endpoint rows of the matrix $(f(d_{ij}))$ has mean $2M$
but value $f(d_*)<2M$ at each endpoint. A third support index therefore
gives a triangle with
\[
 \sum_j f(d_j)>2M+f(d_*)\ge(2+C/V)M+(M/V)^2 .
\]
Using $k^2+(M/V)^2\ge2kM/V$ in \eqref{projthree} again yields
$\Gamma+a(p)\ge BM$. The original weights $w$ were admissible, so
$\E T^2-C\mu\le M$, as required.

\subsection{A comparison using the original weights}\label{weighted}
Here assume $\mu_0\le\mu\le\mu_1$, $p_+<2\mu_0$ and $V>\mu_0$.
Choose $i,j,k$ independently with law $w$, with replacement.
Write $d=d_{ij}$, $e=d_{ik}$ and $f=d_{jk}$. Conditional on $i,j$,
\begin{equation}\label{conditional}
 \E_k(e+f)\ge L_*(d):=2V-\sqrt{(4V-2d)(V-\mu_0)}>d.
\end{equation}
Indeed, writing $v_0=pq$, we have
\begin{align*}
 \Var_\nu S&=v_0-\mu,\qquad
 \Var_\nu(1_{A_i}+1_{A_j})=4v_0-2d,\\
 \Cov_\nu(1_{A_i}+1_{A_j},S)&=2v_0-\E_k(e+f).
\end{align*}
Cauchy--Schwarz gives the lower bound with $v_0,\mu$ in place of
$V,\mu_0$. Decreasing $\mu$ to $\mu_0$ weakens it. To see the effect
of increasing $v_0$ to $V$, put $a=2v_0-d$ and $b=2(v_0-\mu_0)$.
The gap above $d$ is
$a-\sqrt{ab}=(2\mu_0-d)/(1+\sqrt{b/a})$, positive and decreasing
as $v_0$ increases.

Fix $\tau>0$, $\epsilon\ge0$, $b_*=2-\tau\mu_1>0$. Write
$x_+=\max(x,0)$ and define
\begin{align*}
 g_d&=d(d-C)_+,& R_d(x)&=b_*xg_d+\tau d x^2,\\
 U_d(x)&=g_d(g_d+\epsilon)-R_d(x),&
 w_d(x)&=\frac{(U_d(x))_+}{L_*(d)-d}.
\end{align*}
The subscript on $w_d(x)$ denotes a function of a distance, distinct
from the ground weights. For each triple $I=(i,j,k)$ take
$x=(G_I+a(p))/B$. Put $n_d=d(C-d)_+$ and $k_*=2+\tau\mu_1$.
We test the signed inequality
\begin{equation}\label{cyclic}
 \sum_{\rm cyc}\bigl[g_d(g_e+g_f)-R_d(x)+w_d(x)(e+f-L_*(d))
 -k_*x n_d\bigr]+\mathcal J(x)\le0.
\end{equation}
The sum includes all three cyclic orders, also for repeated indices.
First take $\mathcal J=0$. With $D_d=(e+f-d)/(L_*(d)-d)\ge0$
by the triangle inequality, the summand equals
\begin{equation}\label{split}
 g_d(g_e+g_f-g_d-\epsilon)+\min(U_d(x),0)+D_d\max(U_d(x),0)-k_*x n_d .
\end{equation}
This is nonincreasing for $x\ge0$.

\paragraph{A Gram matrix correction.}
For some tests with $C\ge V$ we order $d\ge e\ge f$ and use
$h_d=(-U_d(x))_+$, $\alpha=.98$ and
\begin{equation}\label{gram}
\mathcal J(x)=
\begin{cases}
 \alpha(1-f/V)(h_d+h_e),& f\le V,\\
 -\dfrac{2\alpha}{V^2}\displaystyle\sum_{\rm cyc}
 \sqrt{h_d h_e}\,[V(f-V)+(d-V)(e-V)],& f>V .
\end{cases}
\end{equation}
The left side of \eqref{cyclic} is still nonincreasing in $x$.
In the first case a nonpositive coefficient remains on each $h$.
In the second case every $h$ increases weakly with $x$.

For a common $x$, $\E\mathcal J(x)\ge0$. Indeed $K_{ij}=V-d_{ij}$
is a Gram matrix, being the covariance matrix plus a constant
matrix with entries $V-pq\ge0$. At vertex $i$ project the vectors
of $j,k$ off the vector of $i$. Their inner product becomes
$V-f-(V-d)(V-e)/V$, where $d,e$ are the incident distances.
Multiply by $1_{d>V}1_{e>V}\sqrt{h_dh_e}$. Conditional on $i$,
the mean is the squared norm of a weighted mean vector. Sum over
vertices and multiply by $2\alpha/V$. For $f>V$ in sorted order
the result is exactly \eqref{gram}. Otherwise only the vertex
incident to the two longer edges can contribute, and its inner
product when counted is at most $V-f$. Use
$2\sqrt{h_dh_e}\le h_d+h_e$.

\paragraph{Averaging and extending the interval.}
Substitute $x_*=(\Gamma+a(p))/B$ in \eqref{cyclic}.
Now $w_d(x_*)$ is fixed given $i,j$, so its term has nonnegative
mean by \eqref{conditional}. Put $M_g=\E g_d$, $N_g=\E n_d$.
Since $\E g_dg_e=\E_i(\E_j g_{d_{ij}})^2\ge M_g^2$, averaging gives
\[
 2M_g^2\le b_*x_* M_g+\tau\mu x_*^2+k_*x_*N_g .
\]
This step only needs $\mu\ge\mu_0$. For $\mu\le R_1$ with
$R_1\ge\mu_1$ we get
\[
 (M_g-x_*)(2M_g+\tau\mu_1 x_*)\le k_*x_*N_g+\tau(R_1-\mu_1)x_*^2.
\]
If $x_*=0$ then $M_g=0$. If $M_g>x_*>0$, the second factor is at
least $k_*x_*$. Including the easy case $M_g\le x_*$ gives
\[
 \E T^2-C\mu=M_g-N_g\le \frac{2+\tau R_1}{2+\tau\mu_1}x_* .
\]
This proves \eqref{goal} for $R_1=\mu_1$. For an extended interval
the same conclusion holds with $B$ replaced in \eqref{goal} and
\eqref{master} by any $0<B'\le B(2+\tau\mu_1)/(2+\tau R_1)$.
The three-bit test itself keeps the original $B$.

\section{Four final coordinates}\label{last}
Fix an initial list $I$ as in Section~\ref{tri}. We give a lower
bound on $G^\#-G_I$ uniform in this choice. Use a parameter box
with endpoints $p_\pm,h_\pm$ and a size interval $[a,M]$.
First separate the empty output. Since $m\pi_\varnothing=1/(mh^2)$,
a supporting line for the divergence gives
\[
 mD(\pi_\varnothing,u_\varnothing)\ge
 (1-e^{-t'})Y_0(0)-t'/(a h_-^2)\qquad(t'\ge0).
\]
Use the largest lower bound for $t'=0,.1,\ldots,3$ and divide by
$M$. Write $R_*$ for the divergence on the other rows. If a further
gain $\gamma>0$ is required, suppose to the contrary that
\begin{equation}\label{short}
 G-G_I+R_*+D_J<\gamma .
\end{equation}

\subsection{Finding four points}
Choose twelve points outside $I$, possible because $n\ge15$.
The lightest eight have weight at most $2/3$ in total and each
has weight at most $1/5$, since five points are at least as heavy
as the eighth. Among these eight points there are at most four
three-element members by Pulaj \cite{pulaj} and at most eleven
four-element members by Pulaj and Wood \cite[Theorem 2.3]{pw}
and the smaller support bounds cited there. These results apply
to the union of the members of the indicated size, even when
that union has fewer than eight points.
At most $4\cdot5+11=31$ of the seventy four-subsets contain a
nonempty member, since singletons and pairs are absent. Among the
35 complementary pairs one has both sides free of nonempty members.
Let $T_0$ be its lighter side. Thus $S(T_0)\le1/3$.

\subsection{Entropy at a single step}
For the next bit let $b,b'$ denote the input and output entropies
conditional on their respective earlier bits. Let $A$ be the random
input probability of absence given the input history, $d=\Pr(A=1)$,
$q_i=\E A\ge q$ and $\Delta=b'-\lambda b$. Splitting off $A=1$
in \eqref{cl} for the two independent copies gives
$b'\ge 2db+\phi(q_i-d)b$. In particular
\begin{equation}\label{forced}
 \Delta\ge .381d b .
\end{equation}

We use the size-biased Jensen argument from our
\repo{research/weighted-projections-20261213}{weighted projection notes}
to sharpen \eqref{forced} when the conditional entropy is small.
\begin{lemma}\label{fixed}
For $0\le d_0\le d$ and $d_0<Q\le q$,
\begin{equation}\label{high}
 \Delta\ge .381d_0 b+
 \frac{b}{20(Q-d_0)}[1.06(Q-d_0)-b]_+^2 .
\end{equation}
\end{lemma}
\begin{proof}
Write $v=q_i-d$ and $a_0(r)=H_2(r)/r$. We may assume $b>0$,
so $v>0$. Let $R_0$ have the law of $A$ on $A<1$ reweighted by
$A/v$. Then $\E a_0(R_0)=b/v$. The contribution of two histories
with $A<1$ to the lower bound on $b'$ is
$v^2\E a_0(R_0 R_0')$ for independent copies.
For $0<c\le1$, $a_0(cr)$ is convex as a function of $a_0(r)$.
Indeed $a_0'(r)=\log(1-r)/r^2$. The derivative ratio is
$\log(1-cr)/(c\log(1-r))$, the average of $c^{j-1}$ with
weights proportional to $r^j/j$ for $j\ge1$. Increasing $r$
shifts weight to larger $j$ and decreases both the ratio and $a_0(r)$.
Apply Jensen twice to get $\E a_0(R_0R_0')\ge a_0(r^2)$ where
$a_0(r)=b/v$.

The scalar estimate we need is
\begin{equation}\label{scalar}
 a_0(r^2)\ge \phi a_0(r)+a_0(r)[1.06-a_0(r)]_+^2/20 .
\end{equation}
For $r\le.62$ use $a_0(.62)>1.06$ and \eqref{cl}. For $r\ge.99$
put $L_0=\log(1/(1-r))>4.6$. Using
$1-x\le-\log x\le(1-x)/x$ gives
\[
 \frac{H_2(r^2)}{rH_2(r)}
 \ge\frac{1+r}{r}\frac{L_0-\log 2+r^2}{L_0+1}
 >2(1-.714/5.6)>\phi+1.06^2/20.
\]
The remaining interval is checked in Section~\ref{edgecheck}.
Combine \eqref{scalar} with the term $2db$ and $q_i\ge q$ to obtain
$\Delta\ge b(.381d+g_0(q_i-d))$, where
$g_0(x)=[1.06x-b]_+^2/(20x)$ and $g_0(0)=0$.
Since $0\le g_0'\le1.06^2/20<.381$, we can decrease $d$ to $d_0$
and then $q_i$ to $Q$ in this lower bound.
\end{proof}

\subsection{Choosing the order backwards}
Reveal the coordinates outside $T_0$ first, beginning with $I$.
For all points of $T_0$ we have $d\ge d_0=1/(Mh_+)$, since the
all-zero history forces absence and has probability at least
$\nu(\varnothing)$. Put $Q=1-p_+$. Choose a threshold $\theta>0$
for which \eqref{high} gives $\Delta\ge\gamma/4$ whenever
$b\ge\theta$.

Starting with an empty final segment, prepend any remaining point of
$T_0$ whose entropy conditional on all other points outside that
segment is below $\theta$. Repeat until none qualifies. Place the
remaining points of $T_0$ just before the segment in any order.
Each of these has $b\ge\theta$ because removing conditioning can only
increase entropy. Each point prepended retains the same conditioning
set in the final order.

For a segment $U_0$ just formed, put $H_*=H(X_{U_0}\mid X_{\overline{U_0}})$.
Write $\HH(a,b)=(a+b)\log(a+b)-a\log a-b\log b$ and set
\[
 t_0=.334,\qquad \rho=\exp(-8.32t_0+3.27t_0^2),\qquad
 F_*=\HH(1,\rho).
\]
For the first point of $U_0$ we have $H_*\ge F_*(Q-d)$.
Indeed in each exterior fibre allowing both bit values start with
the rows containing the point. Add the rows missing it one by one.
For an added mass $a'$ the mass already present is at least
$\rho a'$, since any two scores differ by at most $t_0$ and lie in
$[0,1]$. Thus the unnormalized entropy increases by at least $a'F_*$.
The masses added across those fibres sum to $q_i-d\ge Q-d$.

Every point in the segment therefore has $d\ge Q-H_*/F_*$, since its
own shorter segment had no greater conditional entropy by the chain
rule. By \eqref{short}, nonnegativity of the other increments and
\eqref{forced},
\[
 \gamma>.381 H_*(Q-H_*/F_*).
\]
Choose $x>0$ for which the right side exceeds $\gamma$ at $x$ and
$x+\theta$. By concavity the entire interval is forbidden. Starting
at zero, each prepend increases $H_*$ by less than $\theta$, so
$H_*<x$ throughout. All prepended points satisfy $d\ge d_*$ for
any $d_*\le Q-x/F_*$.

\subsection{Counting the edges together}
Suppose the final segment has $r_0>0$ points. Combine nine tenths of
\eqref{forced} with one tenth of the exact increment to obtain
\[
 \Delta\ge\alpha b+b'/10,\qquad
 \alpha=[9(.381)d_*-\phi(1-p_-)]/10 .
\]
We require $\alpha>0$. Conditioning an input bit on all other bits
bounds $b$ below by the sum of $\HH$ on the input masses of its
complete edges. The output terms sum to a tenth of the joint
conditional entropy of the segment.

Within an exterior fibre let $a_j,v_j$ be output and reference masses
$\pi_A,u_A$. Omit the empty row, which can only decrease unnormalized
entropy. Its divergence was used separately. For $\ell'=10/9$,
\[
 \sum_j D(a_j,v_j)+
 \frac{(\sum_j a_j)\log(\sum_j a_j)-\sum_j a_j\log a_j}{10}
 \ge \|v\|_1-\|v\|_{\ell'} .
\]
At fixed total mass the minimizing proportions are proportional to
$v_j^{\ell'}$ by nonnegativity of relative entropy. The minimizing
total is $\|v\|_{\ell'}$. Fill missing vertices with zeros.

Collapse the fibre one direction at a time, replacing pairs by their
$\ell'$-norm. The drop in the sum is the sum over pairs of
$g_1(a,b)=a+b-(a^{\ell'}+b^{\ell'})^{1/\ell'}$.
After $j$ collapses each block norm is at least $2^{-j/10}$ times
its original sum. The function $g_1$ is increasing in each argument,
homogeneous and superadditive by the triangle inequality. Thus each
step counts at least $2^{-j/10}$ times the original edge contributions
in its direction. Telescope and average over orders. Since $r_0\le4$
and $2(.93)^{10}<1$, the coefficient on each edge is at least
\[
 \frac{1}{r_0}\sum_{j=0}^{r_0-1}2^{-j/10}
 \ge (1+.93+.93^2+.93^3)/4>.965\cdot.93 .
\]
The empty row has no edge, so this counts all complete edges and
uses $R_*$ just once.

In units of $m$ times the gain, an edge of lower score $s$ and weight
difference $w=w_i$ therefore contributes at least
\[
 E_0(s,w)=\alpha\HH(F(s),F(s+w))/h_+
 +.965\cdot.93\,g_1(Y_0(s),Y_0(s+w)).
\]
At the mark $M_i$ add $c_2+rw-J(1-w)$ from \eqref{credit}.
Every other lower endpoint is an ordinary row. It cannot be $M_j$
for $j\ne i$ since adjoining $i$ would give a larger member missing
$j$. Use $E(s,w)=E_0(s,w)+(c_0-J(s))/4$ on these edges, since each
row is used at most once per direction. All row credits together spend at most $mD_J$.

For a weight interval $[l,u']$ let $A_0,A_+,A_-$ bound below
$E,E+s/2,E-s/2$ there. Beyond the mark edge we obtain at least
\begin{equation}\label{order}
 \min\{5A_0,\ \max(4A_0,A_++A_0+2A_-+(1-u')/2)\}.
\end{equation}
Indeed six or more edges leave at least five ordinary edges. With
exactly five, Lemma~\ref{shape} gives
$S(B_0)+S(C_0)-S(N_0)\ge1-w$. Use $A_+$ on $N_0$, $A_-$ on
$B_0,C_0$ and $A_0$ on $L_0$.
Take $A_0\ge0$, possible by nonnegativity. We require the mark and \eqref{order} together to give at least
$M\gamma/4$ in each direction. Together with the $4-r_0$ bounds
from \eqref{high} this contradicts \eqref{short}. When $r_0=0$
the four bounds from \eqref{high} suffice.

\section{Certifying the continuous inequalities}\label{verify}
In this section we first treat the range $31\le m\le519$.
In particular $n\le259$ in the dimension estimate below.
The certificate consists of a tree of boxes in $(p,h,W)$, together with
tables of comparisons used at the leaves. We describe how to verify
them. All endpoints and bounds in the proof checks are integers with
explicit scales. The separate sampling tests are diagnostics.

\subsection{The leaves and the size variable}
The tree starts at $[0,500]\times[70,1000]\times[0,500]$ in
thousandths. An internal node splits one interval at its integer
midpoint, including the dividing point on both sides. A discarded
box must contradict $p^2\le W\le p$. Each other leaf gives a mode and
\[
 10^8(c,A,B,t,z,u,v,r,\beta_1,\ldots,\beta_{47}),
\]
with omitted trailing entries interpreted as zero.
In \eqref{master} take the left side minus the right side, substituting
\eqref{input}. Use the following lower bounds for
$\Gamma-B\E T^2$ and add the gain reserved in Section~\ref{last}, initially zero.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Mode & Lower bound & Justification\\
\midrule
$0$ & $-BD\mu$ & $T^2\le DT$\\
$1$ & $g(p,D)-BD\mu$ & Pair attaining $D$\\
$j+2$ & $-BC\mu-a(p)$ & Row $j$ of the comparison tables\\
\bottomrule
\end{tabular}
\end{center}
The last mode indexes \code{rates.json}{\texttt{rates.json}},
\code{lines.json}{\texttt{lines.json}} and \code{gram.json}{\texttt{gram.json}}
in sequence from zero. Append extensions of each Gram row in order,
increasing $\mu_1$ by successive thousandths up to $.230$ where
applicable, rounding $B'$ down to a thousandth. The checker verifies
the coefficient, the $p$ interval and, for weighted tests, the
whole range of $p-W$.

The resulting difference is affine in $W$ and concave in $h$.
Its base quadratic coefficient in $p$ is $-A-B-\phi L$. To use
endpoint chords subtract the positive part of this coefficient times
the squared interval width divided by four. The term $-BD(p-W)$ is
separately affine in $D,p,W$. Mode zero uses $0\le D\le p_+$ even at
artificial corners. Mode one uses the interpolation below. The last
mode adds only an affine function. Thus successive endpoint estimates
suffice, using a mesh in $p$ of step $0.001$ for nonzero modes.

First evaluate $Q_m$ and $\Xi$ with $\ell=n=15$.
For fixed parameter values, substituting $n_0=(m-1)/2$ shows that
the only size dependence is
\begin{equation}\label{size}
 A_0\log m-D_0/m,\qquad
 \begin{aligned}
 A_0&=\lambda-1,\\
 D_0&=\ell(c_2-c_0)+J(0)+J(1)+r-2c_0-t/2 .
 \end{aligned}
\end{equation}
The term $c_0+t/2$ is subtracted separately. The derivative in
\eqref{size} multiplied by $m^2$ is $A_0m+D_0$. Check the two endpoints
and, only when $A_0>0$ and it lies in the interval, $-D_0/A_0$.
At an interior minimum $D_0<0$, so round the argument down for the
logarithm and up for the reciprocal. At endpoints use the sign of $A_0$
for logarithm rounding. The multiplier $\lambda$ is rounded down on
the entire nonnegative input entropy. Taking the minimum at each
corner before interpolation is valid because the resulting corner
bounds hold for every fixed $m$ in the interval.

To restore the actual dimension add the lower bound
\[
 244\min\left(0,\frac{c_0-c_2}{m_*}-
 h_+^2\sum_{\text{power tests }j}\beta_j J_k(c')^2/14^2\right)
\]
where $m_*=M$ for $c_0\ge c_2$ and $m_*=a$ otherwise.
Indeed each of the $n-15\le244$ additional marks saves
$(c_0-c_2)/m$ in \eqref{cap} and increases the cost $h^2\Xi$ by
$h^2$ times the sum displayed above. This comparison uses the same
rounded allowances as the individual row bounds.

\subsection{Bounds on the score functions}
For $N\in\{1000,4000\}$ evaluate $J$ on a mesh of step
$1/N$ with upper estimates $f_j$ at $j/N$. If $E$ bounds $e^P$
on the mesh, $P''\ge-2B$ gives the global upper bound
$E'=E\exp(B/(4N^2))$ for $e^P$. Using $F\le1$, $|F'|\le9$ and
$|F''|\le80$, both $J''$ and $(J-r(1-s))''$ are bounded below by
the negative of
\[
 \begin{aligned}
 M_J={}&2BE'+2|v|+18(|u|+2|v|)+80(|z|+|u|+|v|)\\
       &{}+\sum_i b_i(80+18k_i+k_i^2).
 \end{aligned}
\]
Indeed the square of $P'$ contributes nonnegatively to $(e^P)''$.
Adding $e_J=M_J/(8N^2)$ to the respective mesh maxima therefore
suffices for $c_0,c_2$. In particular we use
$c_2=e_J+\max_j(f_j-r(1-j/N))$, with outward rounding throughout.

Here $b_i$ are the coefficients of the individual exponentials
$e^{-k_i s}$ and powers $(1-s)^{k_i}$ in $2\sum_j\beta_j H_j$.
Their first and second derivatives before scaling have magnitudes
at most $k_i,k_i^2$. Rounding each nonnegative coefficient down
only weakens the lower estimate for $\E P(S(Z))$. We use the
rounded coefficients in $J$ and its curvature bound throughout.
\subsection{Pairs and triples}\label{certtri}
For pairs use zero gain on $0\le d\le0.230$. For
$0.230\le d\le0.480$, $0.330\le p\le0.480$, evaluate \eqref{pair}
on the mesh of step $0.001$ in both variables. For
$\eta(t)=-t\log t$, replace $\eta(p-d)$ below $0.020$ by its upper
tangent there, extending the lower gain estimate to artificial corners.
The pure second derivatives of the modified gain are bounded above
by $200$ on each smooth piece. Indeed $q-d\ge0.04$, each output
cell is at least $0.0016$, and its pure second derivatives have magnitude
at most two. Dropping negative curvature costs at most $4\cdot2\cdot6$
in the output. The input reciprocal terms cost at most
$1.1(25+2/0.23+50)$ and differentiation of the multiplier costs at
most $2\phi\cdot4$. The tangent joins with matching first derivative.
Subtract $2\cdot200(0.001)^2/8=0.00005$ at the grid points.
Subtracting a convex quadratic in \eqref{projpair} needs no further
allowance. On the first interval both endpoints are tested with zero gain.

The fifteen rows $(l,h',b,c',t',u',v')$ of the first table specify
$[p_-,p_+]=[l,h']/1000$, $B=b/1000$, $(C,k)=(c',t')/10^5$
and the two endpoint values $(u',v')/10^8$ of $a(p)$.
The eighty-nine rows $(l,h',b,c',t',u',v',j,k',z')$ of the second
and sixty rows of the third use the same $p,B,C,a$ conventions with $\tau=t'/100$,
$[\mu_0,\mu_1]=[j,k']/1000$ and $\epsilon=z'/10^6$.

For three bits let $d_i$ be the distance of the pair opposite $i$,
$y$ the probability all three are present and $x=1-\sum_i d_i-y$.
The input and output probabilities follow by inclusion-exclusion,
squaring absence probabilities for the output. Put $b_i=q-d_i$
and take $\{i,j,k\}=\{1,2,3\}$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & Input & Output\\
\midrule
Empty & $x$ & $x^2$\\
Only $i$ & $d_j+d_k-p+y$ & $b_i^2-x^2$\\
All except $i$ & $p-d_i-y$ & $q^2-b_j^2-b_k^2+x^2$\\
Full & $y$ & $1-3q^2+\sum_i b_i^2-x^2$\\
\bottomrule
\end{tabular}
\end{center}
The routine \code{tangent.py}{\texttt{tangent.affine}} bounds $G_I$
below on boxes in $(p,d_1,d_2,d_3,y)$. It uses upper tangents to
$\eta$ on the input cells and lower chords on enclosing intervals
for output cells clipped to $[0,1]$. When multiplying the input
bound by $-\phi q$, bound the product of deviations by the product
of their radii. Replace a square with combined coefficient $w$
by its linearization plus $\min(w,0)$ times the squared radius.
Empty cell intervals exclude infeasible boxes.

For \eqref{projthree} order the distances and start with
$C\le d_i\le p_+$, $0\le y\le p_+-C$. Round $\alpha$ up, include
$-\alpha k^2$ and bound $f(d)$ above at center $d_0$ and radius $s$
by $f(d_0)+(2d_0-C)(d-d_0)+s^2$. Add $a(p)$ with slope rounded down
from the left endpoint. The center value minus the sum of absolute
slopes times radii bounds the resulting affine function below.
If the test fails, split the box. An unresolved box stops verification.

\subsection{The weighted comparison}
For \eqref{cyclic} order $d\ge e\ge f$. If $d\le C$ all $g_d,g_e,g_f$
vanish and the inequality follows directly. Otherwise begin with
$d\in[C,p_+]$, $e,f\in[0,p_+]$, $0\le y\le p_+-C$ and the full
interval of $p$. Tighten by ordering, $d\le e+f$ and nonnegativity of
input cells. Both children include the dividing point.

In \eqref{split}, bound $D_d$ above by $D^+$ using the largest possible
numerator and a lower bound on $L_*(d)-d$ at the largest $d$. The gap
decreases in $d$ since $a-\sqrt{2a(V-\mu_0)}$ increases in
$a=2V-d>2(V-\mu_0)$. Round the square root up.
Use the affine lower estimate for $(G_I+a(p))/B$, subtracting five
units from its constant for rounding its five slopes since each
deviation has magnitude at most one. The constant $\min a(p)/B$
is also a lower bound.

In both tests bound $n_d$ below by taking the smaller endpoint
value of $d(C-d)$ and then its positive part, using concavity before
truncation. Multiply by $k_*$ and a nonnegative lower bound on $x$
to obtain the signed contribution.

The first test uses intervals, grouping the first terms of \eqref{split}
as $2(g_d+g_e)g_f-g_f^2-(g_d-g_e)^2-\epsilon\sum g_d$.
The second uses a nonnegative affine lower estimate for $x$ throughout
the box. Linearize $(\sum g_d)^2-2\sum g_d^2-\epsilon\sum g_d$
at the centers of the three $g$ intervals and add the square of the
sum of their radii. For $U_d$, let $\Delta g,\Delta d,\Delta x$ be
deviations with radii $s_g,s_d,s_x$ and let $x_0$ be the central value.
The remainder after linearization is bounded by
\[
 (\Delta g)^2-b_*\Delta x\Delta g-2\tau x_0\Delta x\Delta d
 -\tau d(\Delta x)^2
 \le s_g^2+b_*s_xs_g+2\tau x_0s_xs_d .
\]
Apply the increasing function $u\mapsto\min(u,0)+D^+\max(u,0)$
to the affine upper bound. For $D^+\le1$ either branch bounds it
above. For $D^+>1$ use a chord on any interval $[u-\rho,u+\rho]$
crossing zero. Its slope is $1+(D^+-1)(u+\rho)/(2\rho)$.
Rounding the slope down at the left endpoint costs at most $2\rho$
times one slope unit.

Substitute the chosen affine expression for $x$. For each remaining
$g_d=d(d-C)_+$ use a lower tangent if its coefficient is negative.
For a positive coefficient use an upper chord of this convex function.
\emph{Round both endpoint values up}, round the chord slope down
and anchor it at the right endpoint. This can only increase the
line to the left. Check the two endpoint inequalities by integer
multiplication. The final upper bound is the center value plus the
sum of absolute slopes times radii. The expression is scaled by
$S_0^3$ and its slopes by $S_0^2$, with $S_0=10^{16}$. An error of
one unit in a slope is covered by adding the corresponding integer
radius to the constant. Either test must prove a nonpositive upper
bound or the verifier subdivides.

For \eqref{gram}, if the lower endpoint $l$ of $f$ satisfies $l\le V$,
replace the slope one on the negative part of $U_d,U_e$ by a lower
bound on $1-.98(1-l/V)$. This remains safe across $V$. The same
chord rule uses this left slope in place of one. If $l>V$, bound each
$h_d$ below by the negative part of the interval upper bound on $U_d$.
Use integer square roots rounded down on products of these bounds
and the lower endpoints of the distances in the bracket of
\eqref{gram}. Subtract this payment in both tests.

\subsection{Checking the four final coordinates}\label{edgecheck}
On $[.62,.99]$ the routine \code{scalar.py}{\texttt{scalar.py}}
checks \eqref{scalar} on $9\,637$ intervals $[l,u']$ by comparing
$a_0((u')^2)$ with
$a_0(l)(\phi+[1.06-a_0(u')]_+^2/20)$.
It uses scale $10^{18}$ and the logarithm series below through degree
43. Its tail is below $10^{-21}$ on the reduced interval.
The same rounding argument as below permits $100\,000$ units for
the entropy of two cells.

When the computed lower bound for the difference in \eqref{master}
is nonpositive, \code{suffix.py}{\texttt{suffix.py}} requests the
shortfall plus one unit of $10^{-16}$. Subtract the empty-output
credit with downward rounding. For a positive remainder $\gamma$
try $\theta$ among $.070,.062,.055,.048,.042,.035$.
Round $d_0$ down. For $b\ge\theta$ up to $1.06(Q-d_0)$ evaluate
\eqref{high} in intervals of width $.0001$, using the left endpoint
for the factors $b$ and the right endpoint inside the positive part.
Beyond the cutoff use the linear term. To find $x$ bisect on the
increasing half of the parabola using a lower bound on $F_*$.
Check both endpoints of the forbidden interval and round $d_*$
down to a thousandth.

The routine \code{many.py}{\texttt{many.py}} partitions $[0,.2]$
for $w$ and $[0,1]$ for $s$ with a common step $.010,.005$ or $.002$.
Use closed intervals, clipping the range of $s+w$ at one. Bound
$F$ below at the upper endpoint. For $P$ use the smaller endpoint
value of its quadratic part and the right endpoint for each
decreasing test. The upper bound for $J$ on a bin is its largest
mesh bound there plus $e_J$, and likewise for the marked expression.
For $M_i$ use score $1-w$ and upper score one.

Both $\HH$ and $g_1$ are homogeneous, increasing and concave.
After ordering their lower arguments $a'\ge b'\ge0$, interpolate
at $b'/a'$ on the mesh of thousandths with first argument one,
then multiply by $a'$. A zero pair contributes zero. Lower chords
suffice. In \code{edge.py}{\texttt{edge.py}} the norm is rounded up
by integer ninth and tenth roots, taking one unit above each floor.
The table for $g_1$ includes the factor $.965$ and the bin calculation
applies $.93$. For \eqref{order} use the lower endpoint of the score
bin in $+s/2$ and the upper endpoint in $-s/2$.
Only one successful choice of thresholds and meshes is needed.

\subsection{Arithmetic}
The routines in \code{bounds.py}{\texttt{bounds.py}} use scale
$S_0=10^{16}$. The square of a score on each of the two meshes and
its tilt exponent are exact at this scale. The exponential test products $2a_j\beta_j$
and $a_j^2\beta_j$ are also exact. Bound $e^{(b-d)^2/b}$ above by rounding
its exponent up and then evaluating the exponential upwards. In $J$,
round $e^P$ up and the subtracted product down, selecting the endpoint
for $F$ according to the sign of its multiplier.

For a nonnegative exponential argument at most $1024$, divide by
$1024$, use the degree-18 Taylor sum with directed rounding and add
one upper unit since $3/19!<10^{-16}$. Square ten times. For negative
arguments take reciprocals in reverse order. For logarithms reduce to
$1\le x\le2$ and use the series for $2\operatorname{atanh} t$,
$t=(x-1)/(x+1)$, through degree $35$. The omitted tail is at most
$2(1/3)^{37}/(37(1-1/9))<10^{-16}$. The rounding error on this
interval is less than $100$ units. Indeed $t$ is rounded down by at
most one unit, $t^2$ by less than two, and the Horner partial sums
are bounded by $2/(1-1/9)$. Errors at each stage are discounted by
at least a factor of nine in the next. Fewer than $60$ powers of two
are needed on the fixed-point range used here. The log and entropy
enclosures allow $10\,000$ units, including range reduction.
The final scalar comparison reserves a further $10^{-8}$.

\section{The computation through 520 members}\label{conclusion}
Of the $1\,139$ leaves in \code{sizes.json}{\texttt{sizes.json}},
49 contradict $p^2\le W\le p$. The other $1\,090$ use 86 distinct
base rows of the comparison tables, counting extended rows by parent.
In the table, the first line counts leaves settled over the full
size interval. Each later line treats the same 63 remaining leaves
on a shorter interval, retaining their price vectors.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Odd sizes & Initial estimate & Empty row suffices & Four coordinates\\
\midrule
31--519 & 584 & 0 & 443\\
\midrule
31--159 & 63 & 0 & 0\\
161--299 & 63 & 0 & 0\\
301--399 & 48 & 6 & 9\\
401--459 & 0 & 0 & 63\\
461--499 & 0 & 0 & 63\\
501--519 & 0 & 0 & 63\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Exclusion through 520 members]
A smallest counterexample of size at most 520 gives parameters in
the initial box by Sections~\ref{red} and~\ref{law}. Its odd size
lies in the table. In every surviving box the certified difference
of the left and right sides of \eqref{master} is strictly positive,
using Sections~\ref{tri} and~\ref{last} when required.
This contradicts Lemma~\ref{masterlemma}.
\end{proof}

\subsection{Reproducing the computation}\label{replay}
Use the \repo{research/finite521}{verification package} at commit
\texttt{18258f3fbf294ec1a6cb84071dc7559620c16998}
of \href{https://github.com/long-mathematics/frankl-union-closed-sets}{the Frankl repository}.
In the directory \texttt{research/finite521} run the following in
Bash with Python 3.10 or later and assertions enabled.
\begin{verbatim}
set -eo pipefail
sha256sum -c SHA256SUMS
python3 -IB tables.py 12 | diff -u tables.txt -
python3 -IB replay.py 8 | diff -u replay.txt -
python3 -IB audit.py | diff -u audit.txt -
\end{verbatim}
The first Python command verifies the continuous comparisons used
in the tree. The second checks the scalar inequality and all boxes.
The numerical arguments are worker counts and may be reduced to one.
Neither step requires an optimization solver or a third-party Python
package. The last command checks constants and runs $1\,500$
supplementary floating-point examples outside the proof.

For the fourteen-point input use the
\repo{entropy/finite/universal-frontier/universal151/certificates}{separate
certificate archive and digests}. Extract
\texttt{frankl14-certificate-replay.tar.gz} and run
\begin{verbatim}
cd ground14
python3 -IB verify.py --archives ./archives --jobs 4
\end{verbatim}
This step uses NumPy and a C++20 compiler. The default replay checks
saved census logs and catalogues for an older, broader result. The
specific avoidance and frequency checks needed at fourteen points
are run directly. The verifiers check arithmetic and coverage under
the stated mathematical reductions and cited results.

\section{Longer blocks of final coordinates}\label{longer}

It remains to exclude an odd minimum $521\le m\le599$. The weights,
input law, comparison on three columns and inequality \eqref{master}
stay the same. We allow $n\le299$, so the interval for $n-15$ in
Section~\ref{verify} now ends at 284. When we know $n\ge16$, we can
count the sixteenth mark from the outset, include the cost of this
extra dimension and take the worse endpoint of the remaining affine
bound. We again seek a contradiction to \eqref{short} after specifying
at most three active columns $I$. Write $[a,M]$ for the current size
interval. A subset of the ground is \emph{free} if it contains no
nonempty member.

\subsection{Finding a free block}

\begin{lemma}\label{free}
Every five points contain a free four, every eight a free five,
every twelve a free six and every fourteen a free seven.
\end{lemma}
\begin{proof}
On five points there are at most two triples
\cite[Theorems 8 and 9]{pulaj}. If the nonempty members on these
points have no common point and at least one exists, they contain
one of the following lists up to permutation. Here $123$ denotes
$\{1,2,3\}$ and $\bar i$ denotes the four-set missing $i$.
\[
\begin{array}{ll}
\text{Required members}&\text{Weights in point order}\\
\midrule
123,145,\bar1 &(4,3,3,3,3)\\
123,124,\bar1,\bar2 &(2,2,2,2,1)\\
123,\bar1,\bar2,\bar3 &(2,2,2,1,1)\\
\bar1,\bar2,\bar3,\bar4,\bar5 &(1,1,1,1,1)
\end{array}
\]
Indeed a four-set must omit each point common to the triples.
Each occupied fibre over the other points contains the full five-set,
is union-closed and is stable under union with each listed member.
The \stage{finite551}{five-point check} enumerates all such fibres.
Start with the full set and visit the remaining masks in decreasing
binary order. A mask may be inserted only if its strictly larger
unions with earlier choices and listed members are already present.
The minimum over fibres of the total weight of occurrences minus
that of omissions is zero for each line. Summing over fibres contradicts
strict failure. Removing a common point therefore gives a free four.

Every absent nonempty set has a point missing from every member
inside it, by closure. We may add that point to a free subset of
the rest. On eight points some six-set is absent by
\cite[Theorem 2.5]{pw}. This proves the second assertion, and shows
in turn that every absent nine-set contains a free six.

If twelve points contain no free six, all their sets of sizes nine
through twelve are present. These 299 members contribute 2784
incidences there. Since $2784+3(m-300)>6m$, some other nonempty
member meets the twelve in at most two points. It extends outside,
and joining it to the nine-sets containing its intersection gives at
least $\binom{10}7=120$ distinct additional members. This is
impossible since $2784+9\cdot120>6M$ for $M\le599$.

Finally suppose fourteen points contain no free seven. Let $n_j$
count their $j$-element members. In any absent eleven- or twelve-set
remove a point missed by all members inside. Every nine-set in the
remainder must be present, and hence so is every larger subset.
Counting incidences with absent sets gives
\[
 n_9\ge364-n_{11},\qquad 4n_{10}\ge364-n_{11},\qquad
 10n_9\ge55(91-n_{12}).
\]
Thus the incidence sum from ranks nine through twelve is at least
$(9-24/11+5/2)(364-n_{11})+11n_{11}+1092\ge49322/11$,
exceeding $7m$.
\end{proof}

\subsection{Bounds at a single position}

Use $b,b',d,q_i,Q,d_0$ as in Section~\ref{last}. In a free block
revealed last we always have $d\ge d_0$. The
\stage{finite551}{linear estimates} supplement \eqref{scalar} by
checking $a_0(x^2)\ge a_0(x)(\phi+c-k a_0(x))$ for the listed
pairs $(c,k)$ and $(0,0)$. The proof of Lemma~\ref{fixed} gives
\begin{equation}\label{line}
 \Delta\ge b\{.381d_*+c(Q-d_*)-kb\}\qquad(d_*\le d),
\end{equation}
since $0\le c<.381$. The check uses 18,020 subintervals between
$.62$ and $.9999$. Below this range the correction is nonpositive,
and above it the tail estimate in Lemma~\ref{fixed} gives a ratio
at least $2(1-.695/10.2)>\phi+.204$.
The \stage{finite551/six}{stronger quadratic estimate} replaces
$.381,1.06$ in \eqref{high} by $.3819,1.074$. Here
$2-\phi>.3819$, $a_0(.6185)>1.074$, and the check of
\eqref{scalar} with the new constant uses 51,261 intervals from
$.6185$ to $.99$ and the same tail proof. For a threshold $\theta$
write $H$ for a certified lower bound on $\Delta$ when $b\ge\theta$.
Use \eqref{line} at $d_0$ on intervals of width $.001$ up to $.120$
and the quadratic estimate above that value.

Select the low bits backwards as in Section~\ref{last}, using
$b<\theta$. Number them in selection order, starting with the very
last position, and put $H_j=\sum_{i=1}^j b_i$, $H_0=0$. Given an
upper bound $t_j\le1$ on the total weight selected so far, set
\[
 D(t)=\HH(1,\exp(-8.32t+3.27t^2)),\qquad F_j=D(t_j).
\]
We have two bounds for the mass of omissions in ambiguous histories,
\begin{equation}\label{ambiguity}
 q_j-d_j\le H_j/F_j,\qquad
 q_j-d_j\le b_j/F_j+.722 H_{j-1}.
\end{equation}
For the first, in each such fibre start with the rows containing the
bit and insert those omitting it. The ratio of any two masses is at
least $\exp(-8.32t_j+3.27t_j^2)$, by the score range. Each insertion
therefore increases unnormalized entropy by at least $F_j$ times
the mass inserted. For the second, let $u$ be the omitting mass
in the fibre and $\alpha u$ its largest individual mass. The bit
contributes at least $u\alpha F_j$ by concavity of $\HH(1,\cdot)$.
The remaining entropy on the omitting side is at least
$2u\log 2\,(1-\alpha)$. Indeed a probability vector sorted in
decreasing order is a mixture of uniform laws on initial segments
with the same first atom as maximizer. Use concavity and
$\log k\ge2\log 2\,(1-1/k)$ for integers $k\ge1$.
Sum and use $.722\cdot2\log2>1$.

\paragraph{Five positions.}
Take a free five among the lightest eight of twelve points outside
$I$. We can take $t_j=j/(4+j)$ rounded upwards, since four omitted
points each weigh at least the average selected weight. For $r$
selections, \eqref{line} and the first bound in \eqref{ambiguity} give
\[
 \sum_{j=1}^r\Delta_j\ge .381QH_r
 -(.381-c)\sum_j b_jH_j/F_j-k\sum_j b_j^2 .
\]
At fixed $H_r$ both losses are largest when filling the last slots
first up to $\theta$. Indeed $1/F_j$ increases and
$2\sum_{j\ge l} b_jH_j=H_r^2-H_{l-1}^2+\sum_{j\ge l} b_j^2$.
The \stage{finite551/frontier}{refinement with two witnesses}
uses the second bound in \eqref{ambiguity} with $.722$ weakened to
one. The first loss sum then becomes
$H_r^2/2+\sum_j(1/F_j-1/2)b_j^2$, with the same maximizer.
Between multiples of $\theta$ the resulting losses are convex.
Endpoint checks on the grid either give $\gamma-(5-r)H$ or a
linear lower bound on the gain in terms of $H_r$.

\paragraph{Six positions.}
Order twelve points outside $I$ by increasing weight. If the first
eleven contain an absent nine-set, use a free six there and
$t_j\le j/(j+1)$ before rounding, using the spare point.
Otherwise use any free six of the twelve. Each of the first eleven
has at least eleven edges, from the ten nine-sets and one ten-set
among these eleven that omit it. In this case give the twelfth point
priority if eligible at the first selection. If ineligible, it stays
so. With extra points outside $I$, taking the lightest twelve
improves the weight caps in the same way.

For a position with at most $a'$ previous selections use
\begin{equation}\label{slope}
 \Delta\ge b\max_{c,k}\{.381Q-(.381-c)(.722a'\theta+b/F_j)-kb\}.
\end{equation}
The coefficient decreases weakly in $b$. Test intervals of width
$.0001$ downwards from $\theta$, multiplying the right endpoint
coefficient by the left endpoint entropy. When this first falls
short of the target, round the coefficient down to get a slope for
all remaining entropies. Thus some positions meet their targets
directly. We use edges only where a slope is needed.

\subsection{Using the edges of selected directions}\label{joint}
For a slope $D_*$ combine $(1-\eta)D_*b$ with $\eta(b'-\lambda b)$,
where $\eta=1/10$ or $1/8$ as specified in the check. The input
coefficient is checked positive. Conditional output entropies over
any subset of charged positions sum to at least their joint entropy
given the other positions, by adding conditioning and using the
chain rule. The same calculation works for the aggregate slope
on five positions. In a fibre with output masses $a_i$, references
$v_i$, $A=\sum a_i$ and $V_*=\|v\|_{1/(1-\eta)}$, we have
\begin{align}
 \sum_i D(a_i,v_i)+\eta(A\log A-\textstyle\sum_i a_i\log a_i)
 \ \ge\ \sum_i v_i-V_*+D(A,V_*).\label{collapse}
\end{align}
Minimize at fixed $A$ as in Section~\ref{last}. This retains
divergence on the projected row for a later estimate.
For at most $r$ charged positions divide ordinary row slack by $r$
and average the norm drops as before, with discount
$\sum_{j=0}^{r-1}2^{-j\eta}/r$ or a rounded lower bound.
For $\eta=1/10$ we can use $.933$ in place of $2^{-1/10}$.

\begin{lemma}\label{bases}
Let $\sigma=\sum_x w_x\delta_x$. If direction $i$ has five or six
edges, four distinct ordinary lower endpoints $A,D,B,C$ satisfy
\[
 S(B)+S(C)-\tfrac12(S(A)+S(D))+\tfrac12\sigma\ge1-w_i .
\]
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{five}, with $r_i=r$. Then $d=2$.
A minimizer $y$ has $\delta_y=0$ and occurs on just two bases
$B,M_i$. At least $r-2$ members through $i$ miss $y$, so at least
$r-4$ members missing $i$ through $y$ are outside $P_i$.
Some such member misses a point $z\in M_i$ with
$\delta_z+j_z<r-2$. Otherwise remove the first $r-4$ such members
in increasing size from the projection. Closure survives as in
Lemma~\ref{five}, and the remaining $2(n_0-r+2)+1$ members have
maximum degree at most $n_0-r+2$, impossible. Here all points with
$\delta_z+j_z<r-2$ belong to $M_i$ by the zero case of that lemma.

Joining this member to any base missing $z$ gives $B$. Hence $B$
misses $z$ and contains every base missing $z$, of which there are
at least three. Let $C_*$ be the union of all bases missing $y$.
If it contains $z$, take $C=C_*$ and choose two bases other than
$B$ missing $z$ for $A,D$. Both lie in $B\cap C$ and $B\cup C=M_i$.
Otherwise $C_*\subseteq B$. Each point in $M_i\setminus B$ occurs
on only one base, so has deficit at least two. This gives
$\sigma\ge2(1-w_i-S(B))$. Take $C$ of largest score among ordinary
bases other than $B$, and any two others for $A,D$.
\end{proof}

The bound on $t\E_U S$ in the price estimate leaves $t\sigma$
in $mD_J$ in addition to the row credits. For up to six or seven
directions respectively we check $t\ge9/4$ or $t\ge21/8$ when
using Lemma~\ref{bases}. Each direction may then use $3\sigma/8$.
In the notation of \eqref{order} use lower bounds $A_0,A_+,A_-$
for $E,E+3s/8,E-3s/4$. The contribution beyond the mark is at least
\[
 \min\{6A_0,\ \max(4A_0,2A_++2A_-+3(1-u')/4)\}.
\]
For seven or more edges use six ordinary bases. For five or six
apply the lemma multiplied by $3/4$.

\section{Unpaired omissions and the boundary of a fibre}\label{witness}

An \emph{unpaired omission} in direction $i$ is a member $A$ missing
$i$ for which $A\cup\{i\}$ is absent. Each member inside $A$ is
also an unpaired omission, by closure. If we put $i$ last, each
such member contributes its entire input mass to $d$.

\subsection{How many omissions can be used?}

In any direction there are at least two nonempty unpaired omissions.
Indeed let $N,P$ be the sections omitting and containing $i$, with
$i$ erased. Then $|N\setminus P|-|P\setminus N|$ is positive and odd,
and the empty member lies in $N\setminus P$. If this is its only
member, all other members of $N$ occur twice before projection.
Then $|N|=n_0+1$ and its degrees are at most $\lfloor n_0/2\rfloor$.
If $|N\setminus P|=2$, then $|P\setminus N|=1$, $|N|=n_0+1$
and the degrees in $N$ are at most $\lfloor(n_0+1)/2\rfloor$.
For even $n_0$ this still gives a smaller counterexample.
For odd $n_0$ use $(N\cap P)\cup\{\varnothing\}$, of size $n_0$
and degrees at most $\lfloor n_0/2\rfloor$.
All these families are union-closed and have nonempty union.

More omissions are available if we can choose the direction within
a free six. Consider the fibres on those six points, or project off
one of them with $r$ complete edges and use the five remaining points.
In the latter case identify equal rows. In either case omit the
empty exterior trace, whose fibre consists only of the empty member.
The numbers of rows are $m-1$ and $m-r-1$, respectively. All degrees
are bounded by $d_*=n_0$ and $d_*=n_0-2$, respectively, by
Lemma~\ref{five} and its proof.

For a fibre of size $a$ in a $k$-cube a lower bound on the number
of edges to missing masks is $B_k(a)=ka-2E_k(a)$ where
\[
 E_0(0)=E_0(1)=0,\qquad
 E_k(a)=\max_{\substack{i+j=a\\0\le i,j\le2^{k-1}}}
 \bigl(E_{k-1}(i)+E_{k-1}(j)+\min(i,j)\bigr).
\]
Slice along one coordinate to bound the number of internal edges.
For $k=5,6$ the \stage{finite551/boundary}{boundary check}
verifies subadditivity of $B_k$ modulo $2^k$ on all residue pairs.
This gives a bound from the total alone.

A sharper test uses the sorted list of positive fibre sizes.
Take a suffix of length $l$ with smallest size $h$ whose predecessor
has size strictly less than $2h-2^k$, taking zero for a missing
predecessor. Any two fibres in the suffix share at least $2h-2^k$
masks. Their union trace therefore occurs in the suffix. Adjoin
the empty trace to these $l$ traces and apply minimality, since
$h\ge17$ and $l+1<m$. An exterior point occurs on at least
$\lfloor l/2\rfloor+1$ of them. Consequently the sum of the
smallest $\lfloor l/2\rfloor+1$ sizes in the suffix is at most $d_*$.

The following are strict lower bounds on the sum of the $B_k$ over
the nonempty exterior traces.
\begin{center}
\begin{tabular}{@{}lcll@{}}
\toprule
Odd sizes & Six directions & Five after projection & Complete edges\\
\midrule
$579$--$599$ & $36$ & $5(r-4)$ & $5\le r\le7$\\
$587$--$599$ & $60$ & $5(r-4)+10\,1_{r\le7}$ & $5\le r\le10$\\
\bottomrule
\end{tabular}
\end{center}
To check a proposed upper bound equal to the displayed number,
append nonfull sizes in nondecreasing order, subtracting each size
and its boundary cost from the two budgets. Test completion by full
fibres whenever the remaining size is divisible by $2^k$. Every
completed list violates a suffix inequality. The
\stage{finite551/dense}{first enumeration} and the
\stage{finite551/multiple}{second enumeration} use integer arithmetic.

For $N'$ rows, degree $d'$ and $u$ unpaired omissions, the boundary
in a direction is $2u+2d'-N'$. Thus the second line gives a direction
with at least six nonempty unpaired omissions before projection.
After projection it gives at least two for $r\le7$ and at least one
for $8\le r\le10$. The first line gives four before projection and
one afterwards in its stated range.

\subsection{Turning omissions into entropy estimates}\label{witnesspay}

With no low selection we can place the chosen direction last.
With one low selection we can place the chosen projected direction
immediately before it. In the latter case use the projected laws
of $X,Z$ and retain the last term of \eqref{collapse}. For moderate
$b$ use \eqref{line} with the better of $d_0$ and the lower bound
from \eqref{ambiguity}. For example, a pair of combined weight at
most $.667$ and a last entropy below $.018$ give
$d\ge Q-b/D(.667)-.013$. Compare also with \eqref{high} at $d_0$.

For $b\ge.350$ the derivative of the right side of \eqref{high}
in $d_*$ is at least $.350(.381-1.06^2/20)>.113$.
For $b\ge.320$ the improved quadratic gives a derivative exceeding
$.103$. Increase $d_0$ by the masses of the chosen nonempty
unpaired omissions, using lower bounds and checking the result
stays below $Q$. Each omission of score $s$ therefore adds at least
the indicated derivative bound times $F(s)/h_+$ in units of $m$
times the gain. In a projected group use the smaller lift score.
The reference after \eqref{collapse} is at least that lift's reference.

There is also a divergence contribution. Take the first nonempty
unpaired omissions in increasing size. For the $j$th, say $A_j$
of score $s$ and $f=F(s)$, we have
\[
 m\Pr(Z=A_j)\le
 \frac{2jf+f^2+(j-1)(j-2)\exp(-1.78s-3.27s^2/2)}{mh^2}.
\]
There are at most $j$ proper subrows including the empty row.
Two distinct nonempty proper subrows producing $A_j$ have scores
summing to at least $s$, with sum of squares at least $s^2/2$.
For the first two projected omissions, every union producing one
must use that projected row. Its lifts have total tilt at most $2f$,
and all proper subrows together have tilt at most $1+2(j-1)$.
Thus the corresponding bound is $(4(2j-1)f+4f^2)/(mh^2)$.
Use the supporting line
\[
 mD(\pi_A,u_A)\ge (1-e^{-v})Y_0(s)-v m\pi_A,\qquad v\ge0,
\]
or its projected counterpart. Distinct groups use disjoint
divergences. Take the smaller of the improvement for moderate $b$
and that from the omissions for larger $b$.

\subsection{Allocating the required gain}\label{targets}

Here is how the six-position checks combine the preceding estimates.
Each unselected position gives at least $H$. If there are $r>0$
selections, choose $1\le i\le r$ and give each of the first $i$
positions the target
\[
 A_i=\max\{H,(\gamma-(6-i)H)/i\}
\]
and the others $H$. We may redistribute the first $i$ targets by
adjustments summing to zero. The total is at least $\gamma$.
One can also bound the sum of the edge contributions directly for
each possible number of charged positions. With no selection we
test $6H$ and, if needed, strengthen the last position.

For example, in the additional test for 587 and 589 members, take
$\theta=.018$. Call the case of an absent nine-set among the
lightest eleven case 1, and the other case 2. In case 1 choose a
lightest eligible bit at each step. For $r\ge2$ the table gives
adjustments in units of $1/M$ and the number $k$ used for the
discount and division of row slack in Section~\ref{joint}.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
Case & $r$ & $i$ & Adjustments & $\eta$ & $k$\\
\midrule
1 & 2 & 2 & $(.040,-.040)$ & $1/8$ & 2\\
1 & 3 & 3 & $(.040,0,-.040)$ & $1/8$ & 3\\
1 & 4--6 & 4 & $(.048,.029,0,-.077)$ & $1/10$ & 6\\
2 & 2 & 2 & $(-.075,.075)$ & $1/10$ & 2\\
2 & 3--6 & 3 & $(-.040,.020,.020)$ & $1/10$ & 6\\
\bottomrule
\end{tabular}
\end{center}
In case 1 the weights in selection order are nondecreasing, so the
first $j$ weigh at most $j$ times the current weight bin's upper
endpoint, as well as at most $j/(j+1)$. In case 2 the cumulative
bound one suffices after the first selection since each later
position has at least eleven edges.

With one selection take $i=1$. Up to weight $.500$ use $\eta=1/8$,
and above it use $\eta=1/10$. For a selected weight at most $.330$
and five through seven edges, use two projected omissions. With
eight through ten edges use seven ordinary edges, the mark and one
projected omission. In case 1 the two directions weigh at most
$2/3$ together. In case 2 the selected bit must be the heaviest
of the twelve if it has at most ten edges, giving at most $.660$
together. For weights between $.330$ and $.500$ with at most ten
edges, use the smaller of the projected improvement and the mark
credit for a second weight exceeding $.167$. This covers the case
when their sum exceeds $.667$. With at least eleven edges we can
always use ten ordinary edges and the mark. For weights above
$.500$ the ordered estimate suffices. The case of no selection
uses a mark of weight at least $.400$ if available, and otherwise
six unpaired omissions. The linked checks in Section~\ref{endcheck}
give the corresponding choices for the earlier ranges.

\section{Counting members inside twelve points}\label{inside}

\begin{lemma}\label{count}
If a twelve-set contains no free seven, then it contains at least
189 nonempty members of $\F$.
\end{lemma}
\begin{proof}
Restrict to members inside the twelve-set and add the twelve-set
itself if necessary. The constraints on small members continue to
hold. The minimum size $\tau$ of a set meeting all nonempty members
is at least six, since the complement of a hitting set is free.
Deleting a point and retaining the members avoiding it lowers $\tau$
by at most one. Discarding unused points has no effect.

If $\tau\ge d>0$, the union has size at least $m_d$, where
\[
 (m_1,\ldots,m_6)=(3,6,7,9,10,11).
\]
Indeed the guaranteed free sizes $f_a$ on $a=0,\ldots,11$ points
are $0,1,2,2,3,4,4,4,5,5,5,5$ by Lemma~\ref{free} and the
small-member restrictions. Also there are at least $2^d-1$
nonempty members. Each point of a minimum hitting set has a
member meeting that hitting set just there. Taking unions realizes
all nonempty traces on it.

\paragraph{Successive deletions.}
Delete uniformly from the current union, restricting to the new
union after each deletion. Write $p$ for the path of successive
union sizes, beginning at 12. At a path ending in $n$ write
$t=7-|p|$, so $\tau\ge t$. Relabel the union uniformly.
Let $P_p(a,b,h)$ be the joint probability of the path and the
presence of two fixed sets of sizes $a,b$ intersecting in $h$ points.
The empty set and current union are sure given the path. Its mass
is $P_p(0,0,0)$, initially one. For $u=a+b-h\le n-1$ we have
\begin{equation}\label{delete}
 \binom{n-1}u P_p(a,b,h)=
 \sum_{j\ge u}\binom ju P_{(p,j)}(a,b,h).
\end{equation}
Place the pair uniformly among the surviving $n-1$ positions.
Given the new union size $j$, the fraction of placements inside
is $\binom ju/\binom{n-1}u$. At $u=0$ this is the mass equation.
A child of size $n-1$ occurs precisely when the whole remainder
is present. Single membership there is joint membership with the
remainder in the parent. A pair covering the remainder forces it
by closure.

The \stage{finite601}{integer certificate} uses the following
inequalities through $t=2$. Paths with $n<m_t$ have zero mass.
The number of triples is at most $\lfloor n/2\rfloor$ by
\cite[Corollary 11]{pulaj} on their union, with the three-point
case immediate. Joint probabilities are bounded by the path mass,
each single probability and the probability of either operand
together with the union. Inside a fixed $b$-set the hitting number
is at least $d=t-n+b$. For $d>0$ use both counting bounds above,
multiplying by the indicator of any fixed $a$-set being present.
If the two fixed sets intersect in $h$ points, the multiplicity
for an $i$-subset of the $b$-set meeting the $a$-set in $k$ points
is $\binom hk\binom{b-h}{i-k}$.

\paragraph{Extensions.}
For a present proper nonempty $a$-set $A$ let $N_i$ count $i$-sets
$X$ outside $A$ with $A\cup X$ present. These extensions form the
projection off $A$ by closure. Their hitting number on the $r=n-a$
outside points is at least $l=t-a+f_a$, since we can supplement
a hitting set there by $a-f_a$ points inside $A$. With the path and
membership indicators included, the expectation of $N_i$ is
$\binom ri P_p(a,a+i,a)$. For $l>0$ every $r-l+j$ outside points
contain at least $2^j-1$ nonempty extensions for $1\le j\le l$.
In a $b$-set containing $A$ with $d=t-n+b>0$ and $m_d>a$, the
largest member contains $A$ and has size at least $m_d$.

Put $D=N_1$. We have $N_j\ge\binom Dj$ for $j\ge2$ by closure.
For $b=r-l+1\ge2$ we also have
\[
 \sum_{i=2}^b\binom{r-i}{b-i}N_i\ge\binom Db+\binom{r-D}b .
\]
Every $b$-set of singleton extensions is an extension. Every
$b$-set avoiding them contains an extension of size at least two.
Use the lower lines through consecutive integers for these discrete
convex right sides. For $(r,l)=(5,3),(6,4)$ three more nonnegative
weighted sums are checked by enumeration. Fix the first $D$
singletons, enumerate pair layers containing their pairs, insert
every triple with no smaller nonempty extension and close under
unions. Such triples are forced since $r-l+1=3$. Additional members
can only increase the sums. The two lists have 150 and 698 distinct
count vectors.

\paragraph{Integer bound.}
The objective is $\sum_{j=3}^{12}\binom{12}jP_{(12)}(0,j,0)$.
Multiply by $10^{15}$ and add the 152 nonzero nonnegative integer
multiples in \texttt{weights.json} of constraints written with left
side at most zero, allowing both signs for equalities. This can
only decrease the objective. Each variable lies in $[0,1]$, so
add the negative coefficients to the constant for a lower bound.
After division the result is $189714019588686001/10^{15}>189$.
Integrality gives at least 190 nonempty members, and removing a
possible added top leaves at least 189.
\end{proof}

\section{Seven final points or a large family on twelve points}\label{seven}

We now describe the last test, used on 143 boxes for $591\le m\le599$
and $n=15$. Set $M=599$. Earlier tests, including the estimates of
Section~\ref{witnesspay} with the conservative lower endpoint 587
in the witness bounds, suffice on the other 1654 boxes.

\subsection{Which initial lists need an estimate?}

All 143 boxes use the signed comparison of Section~\ref{weighted}.
For its threshold $C$ we only need $G^\#-G_I\ge\delta$ for the
empty list and for lists containing a pair at distance greater
than $C$. Indeed the empty list gives $\Gamma=G^\#-\delta\ge0$.
At $x_*=(\Gamma+a(p))/B$ use the original $B$, even for an extended
interval. For a triple with some distance above $C$, monotonicity
gives \eqref{cyclic} at $x_*$. For every other triple all $g_d$
vanish, and each summand is $-R_d(x_*)-k_*x_*n_d\le0$.
Now $h_d=R_d(x_*)$, and the Gram correction in descending distance
order is nonpositive for $f>V$ and at most $.98(h_d+h_e)$ otherwise.
Thus \eqref{cyclic} still holds at the common value and the averaging
argument is unchanged. As before $\gamma$ denotes the part of
$\delta$ still needed after using the empty output.

\subsection{A free seven outside the list}

Take such a seven if possible. For the empty list this is guaranteed
by Lemma~\ref{free}. Select a lightest eligible low bit at each step,
with $\theta=.018$. The selected weights are nondecreasing, since
removing conditioning cannot make an ineligible bit eligible.
With $r>0$ selections use the common target
\[
 A_r=\max\{H,(\gamma-(7-r)H)/r\},
\]
where $H$ uses the stronger quadratic. Add the following adjustments
in selection order, in units of $1/(1000M)$, with zero adjustments
for $r<5$.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
$r$ & Adjustments\\
\midrule
5 & $35,\ 30,\ 30,\ 25,\ -120$\\
6 & $60,\ 60,\ 50,\ 40,\ 20,\ -230$\\
7 & $100,\ 90,\ 80,\ 60,\ 20,\ -40,\ -310$\\
\bottomrule
\end{tabular}
\end{center}
The adjustments sum to zero. Round upwards. At selection $j$ with
weight bin upper endpoint $u$, use $t_j=\min(ju,j/r)$ since the
first $j$ weights have average at most that of all $r$. Use
\eqref{slope} with $j-1$ previous selections and Section~\ref{joint}
with $\eta=1/10$ and at most $r$ charged directions.

With no selection, if some weight is at least $.400$, use its mark
credit. Otherwise take any six of the seven and put the direction
with six nonempty unpaired omissions last. Use
Section~\ref{witnesspay} with the transition at $.320$.
The seventh bit keeps its baseline.

With one selection of weight at most $.500$ choose six including
that direction. For five through ten edges take another direction
with a projected unpaired omission. If the two weights sum to at
most $.667$, put that direction immediately before the selected
one and use Section~\ref{witnesspay} with the reference norm in
\eqref{collapse}. Otherwise its weight exceeds $.167$, so use
its mark credit. This mark cannot be an ordinary lower endpoint
for the selected bit. With at least eleven edges use the mark and
ten ordinary lower endpoints. Above weight $.500$ use the ordered
estimate alone. For two or more selections no witness supplement
is needed.

\subsection{No free seven outside the list}

The list now contains a pair at distance $d>C$. Choose twelve
points outside the list and let $\mathcal P$ be the nonempty
members contained there. Lemma~\ref{count} gives at least 189,
of which the estimate needs only 188. Put $x=1-p_- -C$.
The probability of avoiding both active columns is $1-p-d\le x$.
Subtracting the empty member for the input and using independence
for the union gives
\[
 \nu(\mathcal P)\le x-1/(mh),\qquad \Pr(Z\in\mathcal P)\le x^2 .
\]
On $\mathcal P$ alone use
\[
 D(z,y)=D(z,e^{-1/4}y)+(1-e^{-1/4})y-z/4 .
\]
For $e=.44,.46,\ldots,.90$ let $L_e$ be a lower bound on
$Y_0(s)+eF(s)/h_+$ for $0\le s\le1$. Then
\[
 \sum_{A\in\mathcal P}Y_0(S(A))\ge
 Z_0:=\max_e\{188 L_e-e(Mx-1/h_+)\}.
\]
Indeed the sum of $F(S(A))/h_+$ over these members is at most
$m\nu(\mathcal P)$. The check uses intervals of width $.0005$,
taking the smaller endpoint value for the concave quadratic in
the exponent of $Y_0$ and the right endpoint for decreasing terms.
The part of $mR$ extracted this way is at least
$P=.221 Z_0-Mx^2/4$, checked nonnegative.

All remaining nonempty references are at least $.77$ times the
original ones. The norm drop $\sum v_i-\|v\|_{10/9}$ is homogeneous
and coordinatewise nondecreasing by the triangle inequality.
Hence the joint edge estimate may use $.77$ times every reference.
The input masses and the slack in \eqref{cap} are unchanged.
Take a free six within the twelve points and use a common target
$a_* =.8/M$ rounded upwards. Use $t_j=1$, at most five previous
selections and no witnesses. The verifier checks $H\ge a_*$, the
reduced reference estimate of at least $Ma_*$ per charged direction
in scaled units, and $P+6Ma_*\ge M\gamma$. Thus the gain is at
least $6a_*+P/m\ge\gamma$ in this case too.

\section{Completing the proof of the size bound}\label{endcheck}

Each row of the table links to the verification package for that
range. The column bound concerns the chosen minimum. The last
column counts parameter boxes tested after discarding boxes
inconsistent with $p^2\le W\le p$.
\begin{center}
\begin{tabular}{@{}lll r@{}}
\toprule
Odd sizes & Columns & Verification & Boxes\\
\midrule
521--549 & $n\ge15$ & \stage{finite551}{Five coordinates} & 1153\\
551--577 & $n\ge15$ & \stage{finite551/six}{Six coordinates} & 1236\\
579--585 & $n\ge15$ & \stage{finite551/dense}{Dense fibres} & 1795\\
587--589 & $n\ge15$ & \stage{finite551/multiple}{Several omissions} & 1795\\
579--595 & $n\ge16$ & \stage{finite551/sixedges}{Ordered edges} & 1355\\
597--599 & $n\ge16$ & \stage{finite551/boundary}{Cube boundaries} & 1421\\
591--599 & $n=15$ & \stage{finite601}{Seven points or the count on twelve} & 1797\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{main}]
Normalize a smallest counterexample through 600 as in
Section~\ref{red}. Section~\ref{conclusion} leaves $521\le m\le599$
odd and $15\le n\le299$. The first four lines exclude $m\le589$.
For $n\ge16$ the next two lines cover every remaining size.
For $n=15$ the last line covers them all. In each case the
verification gives a strictly positive lower bound for the left
side of \eqref{master} minus its right side, contradicting
Lemma~\ref{masterlemma}.
\end{proof}

\subsection{Replaying the checks}\label{replay-size}

After Section~\ref{replay} use commit
\texttt{5bacb24ef68849495be2122952ee679bb4f17bf5}.
Start with the five-coordinate check in \texttt{research/finite551},
using
\texttt{../finite521} as the prerequisite directory. Run all four
\stage{finite551/frontier}{intermediate checks}, including the ten
additional Gram comparisons, then the six-coordinate,
\stage{finite551/seventeen}{seventeen-column},
\stage{finite551/sixteen}{sixteen-column}, ordered edge, boundary,
dense fibre and multiple omission checks in order. Follow the linked
instructions, checking each manifest and keeping assertions enabled.
In \texttt{research/finite601} run
\begin{verbatim}
set -eo pipefail
sha256sum -c SHA256SUMS
python3 -IB interior.py | diff -u interior.txt -
python3 -IB run.py ../finite551/frontier 12 | diff -u replay.txt -
\end{verbatim}
The first script checks Lemma~\ref{count}. The second checks two
more Gram comparisons and all 1797 boxes. Test 49 checks both cases
of Section~\ref{seven} on each of its 143 boxes. Both scripts use
only the Python standard library.

\section{A minimum on at most fifteen points}\label{ground}

We turn to Theorem~\ref{points}. Suppose it fails. After identifying
equal columns, minimize $m$ among counterexamples on at most fifteen
points. The fourteen-point theorem forces exactly fifteen distinct
columns, even after any further operation preserving strict failure
on this ground. Theorem~\ref{main} and the parity argument of
Section~\ref{red} give
\[
 n=15,\qquad m=2D_0+1,\qquad D_0\ge300.
\]
We may assume $\varnothing\in\F$ and write $V=\bigcup\F$.
There are no singletons or pairs. The proof of Lemma~\ref{five} still
gives $r_i\ge5$ edges in each direction. Indeed the projections
and deletions used there stay within the class of grounds under
consideration. No upper bound on $m$ was needed for that lemma.

\subsection{Comparable columns}

Write $A+i=A\cup\{i\}$ and $A-i=A\setminus\{i\}$. If the column of $y$
is properly contained in that of $x$, replace each member $A$ containing
$x$ but missing $y$ by $A+y$ whenever the latter is absent. The new
members are distinct and none was present. A union involving a moved
member is the old union enlarged by $y$, which is either present or
obtained by the same move. A union of unchanged members cannot have
moved. Otherwise an unchanged constituent containing $x$ would have
had its enlargement present, forcing the enlargement of the union.
Only the degree of $y$ can increase and it stays at most the degree
of $x$. Repeat until stable, which is possible since every effective
step increases total size $\sum_{A\in\F}|A|$.

If $y$ is below both $x$ and $z$, every member containing $x$ also
contains $z$, as is seen by adjoining $y$ when necessary. Interchanging
$x,z$ gives identical columns. Thus proper containments form disjoint
stars. Call the larger column a \emph{center} and the smaller ones
its \emph{leaves}. Write $N_a$ for the number of members of size $a$.
The largest member missing $x$ omits precisely $x$ and its leaves.
Thus $V-x$ is absent exactly when $x$ is a center. In particular
$V-y$ is present for every leaf $y$, and the number of centers
is $15-N_{14}$.

Put $\delta_i=D_0-\deg(i)$ and $\Delta=\sum_i\delta_i$. For any
center $x$ with leaf $y$, stability gives
\begin{equation}\label{center-edges}
 \delta_y-\delta_x=r_y\ge r_x\ge5,\qquad
 \sum_{x\text{ a center}}(r_x+2\delta_x)\le\Delta .
\end{equation}
Indeed the lower endpoints in direction $y$ are exactly the members
containing $x$ but missing $y$. They include every upper endpoint
in direction $x$. For the sum, select one leaf of each center and
use disjointness of the selected pairs.

\subsection{Local bounds}

A collection is Frankl-complete if every finite union-closed family
containing it has a point of the collection in at least half the
members. Let $c(a,k)$ bound the number of $a$-element members inside
any $k$-set. We use $c(a,a)=1$, $c(3,k)=\lfloor k/2\rfloor$ for
$k\ge4$, and
\[
\begin{array}{c|rrrrr}
 k&5&6&7&8&9\\ \hline
 c(4,k)&4&6&9&11&15
\end{array}
\qquad c(5,7)=13,\qquad c(6,8)=25.
\]
These bounds follow from the Frankl-completeness results in
\cite[Corollaries 11--12]{pulaj} and
\cite[Introduction and Theorems 2.2--2.5]{pw}, with
$c(4,9)=15$ from Liu \cite[Theorem 1.4]{liu}. The latter improves
the bound 19 used in some of the earlier certificates. Summing over
one-point deletions supplies other bounds
$\lfloor k c(a,k-1)/(k-a)\rfloor$. These restrictions apply to
members in any subset of $V$ because they are members of $\F$.

For any union-closed family on $k$ points with rank counts $h_j$,
\begin{equation}\label{shadow15}
 (k-j)h_j\le\binom{k}{j+1}+j h_{j+1}.
\end{equation}
Count incidences between members of size $j$ and all sets of size
$j+1$. An absent set has at most one present immediate predecessor,
since two would force it by union.

\begin{lemma}\label{leaves}
No center has four or more leaves.
\end{lemma}
\begin{proof}
We give a shorter version of the
\proofnote{research/finite203/companions/stars.md}{exterior trace
argument} using $D_0\ge300$. Suppose $x$ has $s\ge4$ leaves.
Put $f=\deg(x)$. The $m-f\ge301$ members missing $x$ form a family
$\mathcal A$ on the remaining $14-s$ points, called the exterior.
For $s\ge5$ we may pad the exterior to nine points, where the rank
bounds give at most
$1+4+15+76+75+36+9+1=217$ members.

Let $s=4$. Write $a_j$ for the rank counts of $\mathcal A$ on ten
points. We have $a_3\le5$ and $a_4\le25$. By \eqref{shadow15},
\[
 a_5\le42+a_6,\qquad a_6\le30+3a_7/2,\qquad
 a_7\le15+7a_8/3.
\]
Thus $a_5-a_7-2a_8\le79.5$, and the net deficit relative to six
points per nonempty member is at most $3a_3+2a_4+79.5<145$.
At least $D_0-30\ge270$ members have size at least five.

For each choice of leaves in a member through $x$, let $\HH$ consist
of the exterior parts of those members. Each of the sixteen families
is union-closed and stable under union with $\mathcal A$. All contain
the $r_x\ge5$ lower endpoints $P$ in direction $x$, by stability.
The largest member $M_x$ missing $x$ is the full exterior, since
no exterior column lies below $x$. This member lies in $P$ by
Lemma~\ref{five}.
For $B\in P$ the map $A\mapsto A\cup B$ sends $\mathcal A$ into
$P$ with multiplicity at most $2^{|B|}$. Since
$|\mathcal A|>f\ge16|P|$, each $B\in P$ has size at least five.

We claim that $T=\sum_{C\in\HH}(|C|-4)\ge10$ for each choice of
leaves. Let $b$ be the minimum size in $\HH$. If $b\ge4$, the
full exterior and four other members of $P$ give $T\ge6+4=10$.
We next rule out $b\le1$. Adjoining the corresponding original member would
inject the members avoiding $x$ and its $b$ exterior points into
members containing all these points, since absence of $x$ forces
absence of all leaves. For $b=0$ this contradicts the degree bound
at $x$, and for $b=1$ it contradicts the sum of the two degree bounds.

It remains to take $B\in\HH$ of minimum size $b=2$ or $3$. Write
$h_j$ for the rank counts of $\HH$. Applying \eqref{shadow15} at
$j=2,3,4$ gives
\[
 h_3\le48+2h_5/7,\qquad 2h_2+h_3\le102+3h_5/7,\qquad
 T\ge-102+\tfrac47h_5+\sum_{j=6}^{10}(j-4)h_j.
\]
Send the members $A\in\mathcal A$ of size at least five to
$A\cup B\in\HH$. An image of size $j$ has at most
$\sum_{i=0}^{j-5}\binom bi$ preimages. The bounds are $1,4,7,8,8,8$
for $j=5,\ldots,10$. The coefficient of $h_j$ above is at least
$3/7$ times the corresponding bound. Hence
$T\ge-102+270\cdot3/7>10$, proving the claim.

The exterior points now have total degree at least
\[
 6(2D_0-f)-145+4f+16\cdot10\ge10D_0+15.
\]
This exceeds their combined degree bound.
\end{proof}

\section{Deleting points and restricting the triples}\label{reduce15}

We describe the finite reduction that supplies the upper endpoint.
The quantities used in it will also count forced absences in
Section~\ref{uniform15}. All the bounds in this section concern the
\emph{same} normalized minimum from Section~\ref{ground}. In particular
a bound on its size gives no upper bound for a smallest counterexample
on an arbitrary ground.

\subsection{The largest member inside a set}

For $C\subseteq V$ put
\[
 J(C)=\bigcup\{A\in\F:A\subseteq C\}.
\]
This is a member, possibly empty. Start with $K=V$, delete a uniformly
chosen point $i$ of $K$, and replace $K$ by $J(K-i)$. Record the
strictly decreasing sequence $p$ of sizes visited, ending at $k=|K|$.
The members retained are exactly those inside the new maximum.
All probabilities for a history include the event of reaching it.

Let $P_p(a,b,c)$ be the probability of reaching $p$ and finding two
specified sets present after a uniform relabelling of $K$. Their
respective sizes are $a,b$ and their intersection has size $c$.
Thus the expected number of such ordered pairs, including the history
indicator, is
\[
 \binom ka\binom ac\binom{k-a}{b-c}P_p(a,b,c).
\]
Put $r=a+b-c$. For $r<k$, writing $pj$ for the extended history,
\begin{equation}\label{delete15}
 \binom{k-1}r P_p(a,b,c)
   =\sum_{j=r}^{k-1}\binom jr P_{pj}(a,b,c).
\end{equation}
The pair survives precisely when the deleted point misses its union,
an event of probability $(k-r)/k$. Group surviving pairs by the
new maximum and cancel the common count on their union. The case
$r=0$ includes the empty child. If $j=k-1$, a surviving pair
spanning $K-i$ forces this child, and the child rank counts also
count pairs of nested members in the parent.

There is an equivalent way to keep unused points in the calculation.
Delete points of $V$ in a uniform random order until $n'$ remain.
If the current ground has $v$ points and its maximum has $k$,
then $v-k$ choices leave that maximum unchanged and $k$ choices
take one step of \eqref{delete15}. This gives the joint probability
\[
 Z(j,s,a,b,c)
 =\Pr\bigl(J(C)=B,\ A_1,A_2\in\F\bigr)
\]
under uniform relabelling of $V$, for fixed $B\subseteq C$ of sizes
$j,j+s$ and fixed $A_1,A_2\subseteq B$ with parameters $a,b,c$.
Explicitly, along each history ending at $j$ sum the products of
the choice counts over all placements of the steps among the
$15-j-s$ deletions. Multiply by $P_p(a,b,c)$ and divide by
$(15)_{15-j-s}\binom{j+s}j$, where $(z)_v$ is the falling factorial.
Sum over histories. Write $Z(j,s)$ when both test sets are empty.
The case of an empty maximum can also be recovered by subtraction.

\subsection{Marked points and local counts}

Write $x_A=\ind_{A\in\F}$. In every restriction the inequalities
\[
 x_Ax_B\le x_Ax_{A\cup B},\qquad
 x_A+x_B-1\le x_Ax_B\le x_A
\]
hold pointwise. If a $k$-set $C$ is absent, all its members lie in
a proper subset. Consequently for $a<k$ the number of $a$-element
members in $C$ is at most
\[
 c(a,k-1)+\bigl(c(a,k)-c(a,k-1)\bigr)x_C.
\]
Multiply this inequality by $x_A$ or $1-x_A$ before averaging.
The number of $a$-subsets of $C$ meeting $A$ in $b$ points is
$\binom{|C\cap A|}b\binom{|C\setminus A|}{a-b}$. We may similarly
multiply the original degree bounds by indicators. A restriction
need not itself be a counterexample.

Within the current $K$ put
\[
 D_A=\{i\in K\setminus A:A+i\in\F\},\qquad
 T_A=\{i\in A:A-i\in\F\}.
\]
For a member $A$ put $d_A=|D_A|$, $t_A=|T_A|$. The points of $D_A$
are marked because every member $B\supseteq A$ can adjoin any of
them. In particular all $2^{d_A}$ extensions by subsets of $D_A$
are present. If $W_{v,s}$ counts extensions by $v$ other points
and $s$ marked points, then
\begin{equation}\label{extensions15}
 W_{0,s}=\binom{d_A}s,\qquad
 sW_{v,s}\ge(d_A-s+1)W_{v,s-1}\quad(1\le s\le d_A).
\end{equation}
Count choices of the last marked point added. The number of
$(|A|+2)$-sets with maximum $A$ is exactly
$\binom{k-|A|-d_A}2-W_{2,0}$. Both added points must be unmarked,
and the only remaining obstruction is the larger set itself.
This relates the marks to the deletion probabilities. To count a
second member $B$ we record
\begin{equation}\label{partner15}
 |A\cap B|,\quad |B\cap D_A|,\quad |B\setminus(A\cup D_A)|.
\end{equation}
These three numbers allow us to count the same pair before and after
adding a marked point.

\subsection{The structural certificates}

\begin{lemma}[Computer-assisted]\label{structure}
The normalized minimum has at most three centers and at most two
leaves at each center. It satisfies
\[
 N_{14}\ge12,\qquad N_4\le68,\qquad N_3\le3,\qquad m\le1415.
\]
If there are three triples, they are pairwise disjoint.
\end{lemma}
\begin{proof}
We give the reductions in dependency order. The linked supplements
give the full inequalities, including the orbit multiplicities and
the integer combinations. Section~\ref{coverage} describes the
arithmetic check and how to run the complete sequence.

First select disjoint center--leaf pairs. In such a pair $x,y$ the
pattern $y$ alone is forbidden, while $x$ alone forces the extension
by $y$. Average membership and pair counts under permutations of
the selected pairs and of the remaining points. The
\proofnote{research/finite203/companions/Frankl-four-certificates.md}{center
certificates} exclude six selected pairs, then exactly five and exactly
four centers. Thus $N_{14}\ge12$. A fourth certificate in that
package excludes minimum nonempty rank at least five. For exactly three leaves at
a specified center, distinguish the center, its three leaves and
the eleven other points. The
\proofnote{research/finite203/companions/Frankl-ten-orders.md}{three-leaf
certificate} couples their counts to the first deletion of the
center and excludes this case. Lemma~\ref{leaves} handles larger stars.

Join two triples by an edge when they intersect, labelling the edge
by the intersection size. The classification in \cite{triples}
and the \fifteen{entropy/finite/fifteen/triples}{two four-triple
exclusions on small grounds} leave paths on at most three vertices,
with all labels one except possibly a two at one end. The possible
component supports have sizes $3,4,5,6,7$. Multisets of these sizes
with sum at most fifteen give 49 types including the empty one.

Here is how we use a prescribed collection of triples with support
$B$. At each fixed exterior $I\subseteq V\setminus B$ consider
\[
 \HH_I=\{S\subseteq B:I\cup S\in\F\}.
\]
It is union-closed and closed under adjoining each prescribed triple.
If occupied, it contains $B$. Record separately the indicators of
occupancy and of $\varnothing\in\HH_I$. To list possible fibres,
decide their traces in decreasing size. When adding a trace, its
unions with the prescribed triples and the previously accepted traces
must already be present whenever strictly larger. This is sufficient
because each pair is tested when its second trace is inserted.
Linear inequalities on the resulting counts may be summed over
exteriors. Furthermore, two occupied traces on $I,I'$ force their
union on $I\cup I'$. For example, if $I$ occurs with empty trace
and $I'\subseteq I$, then $\HH_{I'}\subseteq\HH_I$.

The table lists the successive conclusions. The first two calculations
use \eqref{delete15} with the local and degree bounds, first on the
whole ground and then with the stable order. The next two keep the
marks in \eqref{extensions15}. Subsequent steps combine the partner
counts \eqref{partner15} with the fibres just described. Each entry
in the first column links to the derivation for that step.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Calculation & Additional conclusion used & Upper bound on $m$\\
\midrule
\proofnote{research/finite203/companions/Frankl-deletion.md}{Recursive deletion} & & 1826\\
\proofnote{research/finite203/companions/Frankl-normalized-upper.md}{Stable order} & & 1811\\
\reduction{marked-deletion}{Marked deletion} & & 1633\\
\reduction{marked-intervals}{Marked intervals} & & 1553\\
\reduction{extension-partners}{Pairs at both endpoints} & $N_3\le6$ & 1525\\
\reduction{paths}{Triple paths} & $N_3\le5$, at most 17 types & 1519\\
\reduction{disjoint-triples}{Disjoint triples} & Five disjoint triples excluded & 1519\\
\reduction{intersecting-triples}{Intersecting triples} & Exterior of a meeting pair present & 1519\\
\reduction{nine-patterns}{Nine types} & $N_3\le4$, $N_4\le69$ & 1511\\
\reduction{eight-patterns}{Eight types} & $N_3\le3$, $N_4\le68$ & 1499\\
\reduction{six-patterns}{Six types} & Three triples must be disjoint & 1415\\
\bottomrule
\end{tabular}
\end{center}
For clarity, the exterior of a meeting pair $A,B$ is $V\setminus(A\cup B)$.
The intersecting-triples test assumes this exterior is absent, chooses
a point outside the union of all members in the exterior and uses
the resulting missing traces to obtain a contradiction. In the last
step the two remaining types with three triples and an intersection
each have an isolated triple. For each type, distinguish that triple,
the intersection, the two differences and the unused points.
Counting pairs of a specified triple and an arbitrary member by
intersection size recovers the same counts as at the root of
\eqref{delete15}. Equating these counts excludes both types.
The size estimates use the same family throughout. Any lower bound
on $m$ below 601 used in these computations follows from
Theorem~\ref{main}.
\end{proof}

The six types are now the empty collection, one triple, two triples
meeting in zero, one or two points, and three disjoint triples.
We keep all six types together in each of the seven size calculations
below. Thus the only interval left to consider is
\begin{equation}\label{range15}
 601\le m\le1415,\qquad m\ \text{odd}.
\end{equation}

\section{Rank counts in a fibre}\label{rank15}

The interval calculations use further restrictions inside a member.
We give the rank estimate here because the number of points and
the number of traces both matter. The extremal counts come from
the families used by Balla, Bollob\'as and Eccles \cite{bbe} for
total size. We need a bound at each threshold, as in the
\fifteen{tensor/decision-trees/ranks}{rank distribution argument}.

For $u\ge1$ put $k(u)=\lceil\log_2 u\rceil$ and let $w(j)$ count
the ones in the binary expansion of $j$. Define
\begin{equation}\label{rankformula}
 B_t(u)=\binom{k(u)}t+
 \#\{0\le j<u:w(j)>k(u)-t\}.
\end{equation}
Use zero for binomial coefficients outside their range.
For $t\ge k(u)$ this gives $u$. At $u=2^{k-1}$ the formula gives
the same answer with $k$ in place of $k-1$, by Pascal's identity
and binomial symmetry. Thus $B_t(u)$ increases by zero or one at
each step.

\begin{lemma}\label{ranklemma}
Let $\mathcal G$ be a union-closed family of $u\ge2$ sets containing
the empty set, with union of size $a$. For $0\le t<a$ the number of
members of size at most $t$ is at most $B_t(u)$. If $u\le2^{a-1}$
it is at most $B_t(u-1)$.
\end{lemma}
\begin{proof}
Identify a subset of $[a]$ with its integer in binary, the first
point having value one. This orders the sets in colex order.
For $A\in\mathcal G$ choose the least integer $R_A$ such that $A$
is the largest member avoiding $R_A$. The complement of $A$ is
one possible choice. The $u$ distinct sets $R_A$ form a downset
$\mathcal K$. Indeed if $S\subseteq R_A$ could be replaced by a
smaller integer with the same largest avoiding member, the family
of members avoiding it would be unchanged. Replacing $S$ in $R_A$
would give a smaller integer for $A$.

We recall a consequence of Kruskal--Katona \cite{kruskal,katona}.
Among downsets of fixed size the initial segment of colex maximizes
the number of sets of size greater than $b$. This holds also if
we retain only levels at least $h$ and require downward closure
within those levels. We use $h=0,2$. For $b<h$ this is immediate,
and for $b=0$ it follows by considering the empty set.

Here are details for $b\ge\max(1,h)$. For a $b$-set $W$, the sets
whose $b$ largest points are $W$ form one consecutive block starting
at $W$. These blocks occur in colex order, separated only by sets
of size below $b$. Every smaller-rank set preceding $W$ extends to
a $b$-set no later than $W$, by filling with the smallest unused
points. To see this, compare at the largest differing point. If
filling strictly below it is impossible, $W$ must use that point
and every smaller point.

Suppose the initial segment contains $c$ sets at level $b$.
A competing downset with fewer than $c$ has its counts on each
higher level bounded by those of the first $c-1$ complete blocks,
by the shadow theorem applied down to level $b$. All those blocks
are present. With more than $c$ sets at level $b$, the downset
has at least as many sets on levels $h$ through $b$ as the initial
segment, by the lower shadows of the first $c+1$ sets at level $b$.
Subtract from the total. In case of equality of the level counts,
use the first argument with $c$ blocks if they are complete, and
otherwise the second with the first $c$ sets. This proves the claim,
including the case $c=0$.

Put $k=k(u)$. For $t<k$ take the pairs $(A,R_A)$ with $|A|\le t$
and $|R_A|\le k-t$, in decreasing order of $|A|$. Each earlier
member meets every later witness, since otherwise it would lie
inside the later member. Frankl's skew two families theorem
\cite{skew} bounds their number by $\binom kt$ after padding to
the prescribed sizes with private points. At $t=0$ this is
immediate. Apply the downset comparison to the remaining witnesses
of size greater than $k-t$. This proves the first bound.

Suppose $u\le2^{a-1}$, so $a>k$. For $k\le t<a$, omitting the top
member from the count gives the desired bound $u-1$. Let $t<k$
and identify equal columns, obtaining $d\ge k$ points. Identification
can only decrease sizes. If $d>k$, order the points of the reduced
family by nonincreasing degree before choosing witnesses. Each
singleton is a chosen witness. Otherwise its column would be the union
of earlier columns, each of at least its degree, contrary to
separation. Thus after removing the empty witness and all singletons
there are at most $u-k-2$ witnesses left. The first $u-1$ integers
have at most $k$ singleton sets, so contain at least this many
nonsingletons. Apply the comparison with $h=2$ to bound the count
above $k-t$ by that for the first $u-1$ integers. This gives
$B_t(u-1)$, using the observation after \eqref{rankformula} if
$u-1$ is a power of two.

Finally let $d=k$ and suppose that the stronger bound fails. Both
the original and the reduced family then have exactly $B_t(u)$
members of size at most $t$. In the reduced family equality holds
in the set-pair bound. Each of those $\binom kt$ intervals
$[A,[k]\setminus R_A]$ contains a $t$-set. The intervals are disjoint
since $A$ is the largest member inside any set in its interval.
Hence distinct $t$-sets $Y$ have distinct largest members $J(Y)$.

Take a point $x$ representing at least two original points. Some
member of size at most $t$ contains $x$, since otherwise the count
is at most $\sum_{j=0}^t\binom{k-1}j=B_t(2^{k-1})\le B_t(u-1)$.
None of size exactly $t$ can contain $x$, since it would leave the
count upon expanding the columns. Choose a $t$-set $Y$ with
$x\in J(Y)$ maximizing $|J(Y)|$. Replace one point of
$Y\setminus J(Y)$ by a point outside $Y$. The new largest member
contains $J(Y)$ and differs from it, a contradiction.
\end{proof}
\subsection{Applying the rank estimate}

Fix a member $C$, an exterior trace $E\subseteq V\setminus C$ and
a required subset $B\subset C$ of size $f$. Put $a=|C|-f$. The family
\[
 \{S\subseteq C\setminus B:E\cup B\cup S\in\F\}
\]
is union-closed. If occupied, it contains the full $a$-point trace
$C\setminus B$ by adjoining $C$. Let $n_j$ count traces of size
$j\ge1$. For $x=\sum_j n_j>0$ adjoin the empty trace if necessary.
For $1\le t\le a-2$ Lemma~\ref{ranklemma} gives
\begin{equation}\label{rankrow}
 y=\sum_{j=1}^t n_j\le B_t\bigl(x+\ind_{x\ge 2^{a-1}}\bigr)-1.
\end{equation}
If $D>0$ and $(Lx+c)/D$ bounds the right side from above at the
integers $1,\ldots,2^a-1$, use $Dy\le Lx+c n_a$.
This includes the unoccupied fibre. The
\prior{rankbounds}{rank calculation} checks the lines at all
required integers. To sum an inequality $\sum_j v_j n_j\le0$
over the \prior{anchored}{choices of $B$}, a member meeting $C$
in $j>f$ points contributes $\binom jf v_{j-f}$, and all others
contribute zero.

For small traces one can enumerate the rank counts themselves.
On six points, discard the empty trace, start with the full set
and process the remaining nonempty sets in decreasing rank. For
each candidate, branch on inclusion or omission. Inclusion requires
that every union with a previously selected set be selected already.
If such a union differs from both inputs, it has strictly larger
rank than either. For the separate case of two prescribed disjoint
triples require also closure under adjoining each triple, and count
traces by the unordered pair of their intersection sizes with the
triples. Omitting a set forbids all later traces forced to extend
to it. Permutations preserving the counts give bijections between
completions, so it suffices to retain one representative of each
prefix orbit before processing rank three.
The \prior{sixranks}{rank enumeration} checks 87 linear inequalities
on $11\,981$ profiles. The \prior{fibres6}{two-triple enumeration}
checks 42 on $88\,699$ profiles. The numbers refer to distinct
vectors of counts. Only validity on every vector is needed.

\section{Counting the same pairs in different ways}\label{moments15}

Fix an interval $l\le m\le h$ in \eqref{range15}. In each interval
we use the constraints from Lemma~\ref{structure} and the counting
rules below. The \paired{verify.py}{common verifier} specifies the
selected instances and their order. It substitutes $l,h$ in the
size comparisons throughout. We give details of how the different
counts refer to a single family, since separate distributions of
the ranks would lose this information.

\subsection{An intermediate set and its neighbours}

Let $C$ be a uniform $a$-set, whether present or absent. Count
members of each rank inside $C$, above $C$, and according to the
size of their intersection with $C$. Include the indicators of the
events $C\in\F,\ d_C=d$ and $C\in\F,\ t_C=t$. For any vector $v$
of these counts and indicators, $\E vv^{\mathsf T}$ is positive
semidefinite. More generally a nonnegative weight inside the
expectation preserves this property.

For example, for a pair of members $A,B$ inside $C$ group by
$J(C)$ and use $Z$ from Section~\ref{reduce15}. If $A$ lies
inside $C$ and $B$ contains $C$, delete points in a uniform order,
requiring the intermediate ground of size $|B|$ to be present.
At that step the maximum must have size $|B|$. Continue to size
$a$ and count the allowed positions of $A$ in the maximum there.
The choices of $B$ above a given $C$ contribute
$\binom{15-a}{|B|-a}$. For two arbitrary members of specified
ranks and intersection size, choose $C$ separately on the four
parts of their Venn diagram. For a count times an indicator at
$C$ use \eqref{partner15} or the analogous count with $t_C$ fixed.

Weighting an interior pair on present $C$ by $15-a-d_C$ counts
choices of $i\notin C$ with $J(C+i)=C$. Subtraction from $15-a$
times the unweighted count gives the weight $d_C$. The
\reduction{host-deletion}{deletion in a larger ground},
\reduction{interior}{interior counts},
\prior{middle}{intermediate sets} and
\prior{links}{joint neighbourhoods} give the full matrices.
We use the counting identities from these calculations. Their
earlier numerical upper bounds on $m$ are unnecessary here.

For each possible value of $t_C$ we may also impose the local
rank constraints in the corresponding fibres. As an example, fix
an exterior and let $z$ of the $t_C$ immediate predecessors occur
as traces on that exterior. Every trace must contain the other
$t_C-z$ distinguished points. Indeed, if $C-i$ is a member and a
trace misses $i$, adjoining $C-i$ gives that predecessor as a trace.
Consequently the number of traces of size $j$ is at most
$\binom{a-t_C+z}{a-j}$. This is a convex sequence in $z$.
For $t_C>0$ its chord between $0$ and $t_C$, with $z$ bounded by
the number of traces of size $a-1$, gives a linear inequality.
For an empty fibre set all counts to zero, multiplying the constant
by the full-trace indicator. The \prior{predecessors}{predecessor
calculation} uses this inequality and \eqref{shadow15}.
When only a face of the fibre varies, its support may be smaller
than the face. The \paired{check_subfaces.py}{face enumeration}
checks dimensions three through five on every support size,
padding the rank counts by zeros.

\subsection{Squares from intersections}

For subsets $A,B$ of a $v$-point set write $a=|A|$, $b=|B|$,
$c=|A\cap B|$. For $2q\le v$ define
\begin{equation}\label{kernel15}
 K_q^{(v)}(a,b,c)=
 \sum_{j=0}^q(-1)^j\binom qj
 (c)_{q-j}(v-a-b+c)_{q-j}(a-c)_j(b-c)_j .
\end{equation}
This is a Gram kernel. For each ordered list of $2q$ distinct
points $s_1,t_1,\ldots,s_q,t_q$ take the coordinate
\[
 2^{-q/2}\prod_{j=1}^q
 \bigl(\ind_{s_j\in A}-\ind_{t_j\in A}\bigr).
\]
A positive factor in the inner product joins the intersection
to the complement of the union, and a negative one joins the two
differences. Each has two orientations, giving \eqref{kernel15}.
Summing the vectors within ranks gives matrices whose entries are
linear in ordered pair counts. The same argument works separately
in each deletion history.

To retain the triple information, place the triples of each type
in fixed positions and average over their symmetries. For disjoint
triples use one block per triple and one for unused points.
For an intersecting pair use the intersection, the two differences
and the unused points. Within a type $\tau$ let $o(A)$ be the orbit
of $A$ and $p_\tau$ the probability of the type. Record the joint
probability $x_{\tau,o(A)}$ of this type and $A\in\F$. For example,
\[
 x_{\tau,o(A)}+x_{\tau,o(B)}
 \le p_\tau+x_{\tau,o(A\cup B)} .
\]
Summing the orbit counts over types recovers the rank counts and
the counts of pairs of a triple and a member. Also apply
\eqref{kernel15} at $v=15$ with coefficients
$w_{|A|}x_A-y_{\tau,o(A)}$ for fixed integers $w,y$.
On expansion the first term uses the original pair counts because
the kernel is invariant under relabelling. The mixed and constant
terms use $x_{\tau,o(A)}$ and $p_\tau$, respectively.
The \prior{harmonic}{centred squares} thus compare both descriptions
without dividing by $p_\tau$.

\subsection{Adjacent ranks}

For each center $x$ fix one leaf $y$. Call a member containing $x$
but missing $y$ a split for this pair. Write $S_a$ for the collection
of these members of rank $a$, and $U_a$ for members of rank $a$
missing $x$ that can adjoin it. Such members necessarily miss
$y$ as well. Count predecessors of splits to obtain
\begin{equation}\label{split15}
 \sum_{B\in S_{a+1}}t_B=|U_a|+\sum_{A\in S_a}(d_A-1).
\end{equation}
Removing $x$ gives the first term. Otherwise the predecessor is a
split, from which every addition except $y$ gives another split.
Adjoining $y$ maps splits bijectively to members from which $y$ can
be removed. All removals except possibly $x$ persist, and $y$
itself can now be removed.

If there are $z$ splits for this pair, each $A\in S_a$ satisfies
\[
 z\ge\max\left\{5,\left\lceil\frac{l+1}{2^a}\right\rceil,
          2^{d_A-1}+(t_A-1)_+\right\}.
\]
For the three terms use \eqref{center-edges}, join $A$ to the
members missing $x$ with at most $2^{a-1}$ preimages per split,
and count the extensions avoiding $y$ together with the proper
immediate predecessors that are splits. Thus the sum of the
reciprocals of these lower bounds over the splits of a fixed
pair is at least one. The \prior{transport}{adjacent-rank counts}
sum these inequalities over the chosen pairs and also identify
the largest-member counts in each triple type with the values of $Z$.

\section{The entropy cost of forced absences}\label{uniform15}

From now on let $X,Y$ be independent \emph{uniform} members,
$W=X\cup Y$, and
\[
 \mathcal D=\log m-H(W).
\]
Union closure makes $\mathcal D$ the relative entropy of the law
of $W$ from the uniform law on $\F$. We will bound it from below
by grouping the ordered pairs giving each union. First we obtain an
upper bound in which the same ordered pairs enter in a different way.

Let $s_i=m-\deg(i)$ and $u_i=s_i-r_i$. Thus $u_i$ counts the
members missing $i$ that cannot adjoin it. Put
$Q=\sum_i r_i u_i$. Reveal the coordinates in a uniform random
order independent of $X,Y$. For a fixed order, at a position with
$t$ coordinates still to be read, including the current point $i$,
let $d$ be the probability that the preceding bits of $X$ force
$i$ absent. Set $L_t=m\E_{\rm order}d$. At the last position an
omission is forced precisely when it is unpaired, so that
\[
 L_1=\frac1{15}\sum_i u_i.
\]

\begin{lemma}\label{entropy15}
For $1\le k\le15$ and $l\le m\le h$,
\begin{equation}\label{jointbudget}
\begin{split}
 m^2\mathcal D+(2-\phi)\log 2
 \left(\frac{2k}{15}Q-h\sum_{t=2}^k(L_1-L_t)\right)
 \ \le\ &(1-\phi/2)m^2\log m\\
         &{}-(\phi/2)m\log m .
\end{split}
\end{equation}
The estimate also holds with the expression in parentheses replaced
by zero.
\end{lemma}
\begin{proof}
For each fixed order let $b_i,b'_i$ be the conditional entropies
of the current bit of $X,W$, given their respective preceding bits.
Let $a,c$ be the two conditional probabilities of absence at $i$
given the respective input histories. They are independent copies
of a random variable with
\[
 \E a=s_i/m\ge q_*=(m+1)/(2m),\qquad
 \Pr(a=1)=d,\qquad \E H_2(a)=b_i .
\]
Conditioning on both input histories gives
$b'_i\ge\E H_2(ac)$. The events $a=1$ or $c=1$ together contribute
$2db_i$, since the overlap contributes zero. On $a,c<1$ use
\eqref{cl}. Independence gives at least
$\phi(s_i/m-d)b_i$ on this part. Hence
\begin{equation}\label{bit15}
 b'_i-\phi q_*b_i\ge
 (2-\phi)d b_i+\phi\frac{\delta_i}{m}b_i.
\end{equation}
The chain rule sums the left side to
$\log m-\mathcal D-\phi q_*\log m$.

Conditioning on all other bits leaves the input bit equally likely
to be zero or one on the $2r_i$ endpoints and determined elsewhere.
Thus $m b_i\ge2r_i\log 2$. Each member counted by $md$ is among the
$u_i$ unpaired omissions. Since $2r_i\le m\le h$,
\[
 2r_i md=2r_i u_i-2r_i(u_i-md)
 \ge2r_i u_i-h(u_i-md).
\]
At each position $i$ is uniform on $V$. Thus the expectation of the
first term on the right is $2Q/15$, and that of $u_i-md$ is
$L_1-L_t$. Retain the first term of \eqref{bit15} at the last $k$
positions, multiply by $m^2$ and average. This gives
\eqref{jointbudget}. Dropping both nonnegative terms everywhere
gives the other assertion.
\end{proof}

\subsection{Recovering the forced absences by deletion}

Fix the input member $A$ and let $T$ be the set of $t$ points
still unread. All possible members with the observed history lie
in $C=A\cup T$. Moreover $J(C)$ contains $A$ and agrees with it off
$T$. Thus exactly the points of $C\setminus J(C)$ are forced absent
among $T$. For $n'=|C|$, $j=|J(C)|$ and $a=|A|$, there are
$\binom a{t-n'+a}$ choices of $T$ once $A,C$ are given. With the
notation of Section~\ref{reduce15} this proves
\begin{equation}\label{forced15}
\begin{split}
 L_t={}&1-\sum_{j=3}^t\binom tj Z(j,t-j)\\
 &+\sum_{n',j,a}
 \frac{\binom{15}{n'}\binom{n'}j\binom ja(n'-j)
                  \binom a{t-n'+a}}{t\binom{15}t}
 Z(j,n'-j,0,a,0).
\end{split}
\end{equation}
In the last sum $3\le j<n'\le15$ and $a=0$ or $3\le a\le j$.
The first line counts the empty maximum. In this case $A$ is empty,
$C=T$, and every remaining point is forced absent. This contribution
is retained even though the positive deletion histories stop before
the empty maximum.

\section{Ordered pairs and their unions}\label{pairs15}

\subsection{Two bases in one direction}

Fix $i$. On $V-i$ form the three union-closed families
\[
 \F_1=\{A\subseteq V-i:A\in\F\},\qquad
 \F_2=\{A\subseteq V-i:A+i\in\F\},\qquad
 \F_0=\F_1\cap\F_2 .
\]
A base in $\F_0$ is paired in direction $i$. The sizes of the
three families with indices $1,2,0$ are $s_i,\deg(i),r_i$.
For $x,y\in\{0,1,2\}$ let $M_{xa,yb,c}$ count ordered pairs
$A\in\F_x$, $B\in\F_y$ with $|A|=a$, $|B|=b$ and $|A\cap B|=c$,
summed over $i$. In particular put
\[
 K_{abc}=M_{0a,1b,c},\qquad U_{abc}=M_{0a,2b,c},\qquad
 R_{abc}=M_{0a,0b,c}.
\]
Counting a paired base and an unpaired omission in direction $i$
now gives
\begin{equation}\label{qunpaired}
 Q=\sum_{a,b,c}(K_{abc}-R_{abc}).
\end{equation}

To compute $K,U$ fix $a,c$ and group ordered members $A,B'$ by
$d=d_A$, $v=|B'\setminus(A\cup D_A)|$ and $s=|B'\cap D_A|$,
as in \eqref{partner15}. Let $N_s$ denote the count with $d,v$
also fixed. For $b=c+v+s$, the contributions to $K_{abc},U_{abc}$
are $(d-s)N_s$ and $(s+1)N_{s+1}$, respectively. In the first
case choose a mark outside $B'$, in the second remove a mark
inside $B'$. A pair counted by $R$ must arise in both ways in
the same group. Consequently, suppressing $a,b,c$,
\[
 R\le U,\qquad
 R+\sum_{d,v,s}\bigl((d-s)N_s-(s+1)N_{s+1}\bigr)_+\le K .
\]
Each positive part can be represented by a nonnegative variable
at least as large as the difference.

Let primes exchange the two bases. Among pairs $A,B\in\F_1$,
$K+K'-R$ counts those with at least one base paired. All can adjoin
$i$ to their union. Thus we can subtract from the total the pairs
with $J((A\cup B)+i)=A\cup B$. The latter count is
\[
 15\binom{14}a\binom ac\binom{14-a}{b-c} Z(a+b-c,1,a,b,c).
\]
Likewise $U+U'-R$ is bounded by the number of pairs in
$\F_2\times\F_2$, and $U+K'-R$ by that in $\F_1\times\F_2$,
with the same ranks and intersection size. These comparisons use
the same variable $R$ as \eqref{qunpaired}.

\subsection{How often can a member be a union?}

Partition the possible outputs $C$ by their rank $j$ and $d_C$.
For a second partition refine ranks $7$ through $14$ also by $t_C$.
For each class let $N$ count its members, $M=mN$ and $P$ count the
ordered input pairs with union in the class. The probabilities under
the uniform and union laws are $M/m^2$ and $P/m^2$. Grouping terms
in relative entropy and taking a tangent at any $y>0$ gives
\begin{equation}\label{div15}
 m^2\mathcal D\ge
 \sum_{\rm classes}\bigl(P\log(P/M)-P+M\bigr)
 \ge\sum_{\rm classes}\bigl(P\log y+(1-y)M\bigr).
\end{equation}
An empty class contributes zero. Each class can use its own $y$.
We introduce a nonnegative variable for each middle summand and
impose the indicated lower bounds for a list of rational $y$.
The two partitions give separate lower bounds for the same
$\mathcal D$.

The counts $M$ are obtained by classifying the first member of
an arbitrary ordered pair. The counts $P$ at rank $j$ come from
pairs with $a+b-c=j$. To further restrict $P$ write $P_{jd}$
for the total at $j,d$. Mark a point outside the union that
cannot be adjoined. Then
\[
 \sum_d(15-j-d)P_{jd}
 =(15-j)\binom{15}j\sum_{a+b-c=j}\binom ja\binom ac Z(j,1,a,b,c).
\]
Indeed the union is then the maximum inside its enlargement.
Also $D_A\setminus B\subseteq D_{A\cup B}$. Thus the number of
pairs with $|D_A\setminus B|\ge s$ and union of size $j$ is at
most $\sum_{d\ge s}P_{jd}$.

In a refined class, $lN\le M\le hN$ and
\[
 (3+2t)N\le P\le3^jN.
\]
Each member is its own union with itself and with the empty set
in both orders. It also pairs in both orders with each immediate
predecessor. Each point in a union has at most three input patterns.
A further inequality, with $P_{jdt}$ the refined counts, is
\begin{equation}\label{pred15}
 \sum_{d,t}tP_{jdt}\ge\sum_{a+b-c=j-1}(2K_{abc}+R_{abc}).
\end{equation}
From a pair of bases with union of size $j-1$, add $i$ to either
input when possible, or to both when both are paired. The new
union has a predecessor obtained by removing $i$. The resulting
pair and $i$ recover the original bases and the choice made.

\subsection{The three sections and their exact membership states}

For each $q=0,\ldots,7$ use the matrix on indices $(x,a)$ with entries
\[
 \sum_c M_{xa,yb,c} K_q^{(14)}(a,b,c).
\]
It is positive semidefinite by \eqref{kernel15}, summing the Gram
vectors by section and rank for each $i$ and adding the resulting
matrices over $i$. Also, if $A\subseteq B$, $A\in\F_0$ and
$B\in\F_1$, then $B\in\F_0$ by adjoining $A+i$. We may multiply
$|\F_1|-|\F_2|-1\ge0$ by any rank count in each of the disjoint
states
\[
 \BB_-=\F_1\setminus\F_0,\qquad
 \BB_+=\F_2\setminus\F_0,\qquad
 \BB_*=\F_0 .
\]
The \paired{sections.py}{section counts} give all pair counts of
these states by subtraction. They are nonnegative and on the diagonal
the two states agree.

Fix the state of $A$ and a collection of possible states for $B$.
The possible states of $A\cup B$ follow by taking unions of the
available lifts. For example, if $A$ is paired and $B\in\F_1$,
both lifts of $A\cup B$ occur. If only $A+i$ occurs, any occupied
$B$ forces the upper lift. With fixed $|B\setminus A|$ and
$|A\cap B|=c$, at most $\binom ac$ bases $B$ give a specified
union. The \paired{status.py}{state comparisons} also sum the
degree bounds over the points inside and outside $A$, omitting
$i$, and use \eqref{shadow15} on fixed exterior traces in each
of $\F_0,\F_1,\F_2$ and $\F_1\cup\F_2$. The last family is the
projection off $i$, hence union-closed.

\subsection{Common directions counted at either endpoint}

At fixed ranks $a,b$ and intersection size $c$, sum over the
original ordered members $A,B$. Counting a paired direction at
its lower or upper endpoint gives
\[
 \sum_{A,B}|D_A\cap T_B|=R_{a,b-1,c},\qquad
 \sum_{A,B}|T_A\cap T_B|=R_{a-1,b-1,c-1},
\]
where impossible indices give zero. Delete the common point
wherever present to recover the bases. For the first count put
$x=|D_A\cap B|$, $y=\min(t_B,b-c)$, and for the second put
$x=t_A$, $y=\min(t_B,c)$. The relevant intersection has size at
most $\min(x,y)\le\min(x,k)+(y-k)_+$ for every integer $k\ge0$.
These \paired{overlap.py}{upper bounds} use only separate counts
at the two endpoints.

One can also use the joint distribution of $d_A,t_A$. For ranks
$3\le a,b\le14$ let $J_{abdt}$ count ordered members of ranks
$a,b$ with $d_A=d$, $t_A=t$. Its two marginals are the earlier
counts, and
\[
 2N_{adt}+\sum_{b=3}^{14}J_{abdt}=mN_{adt}
\]
where $N_{adt}$ counts possible first members. The other choices
of $B$ are $\varnothing,V$. Write $E_0(A)=D_A$, $E_1(A)=T_A$
and $E_I(A)=\bigcup_{i\in I} E_i(A)$ for
$\varnothing\ne I\subseteq\{0,1\}$. For fixed ranks $a,b$ let
$L'_k,H'_k$ count pairs with $|E_I(A)|\ge k$ and
$|E_{I'}(B)|\ge k$, respectively. Then
\begin{equation}\label{tails15}
 \sum_{i\in I,\,j\in I'}\sum_c R_{a-i,b-j,c}
 =\sum_{A,B}|E_I(A)\cap E_{I'}(B)|
 \le\sum_{k=1}^{15}\min(L'_k,H'_k).
\end{equation}
The equality uses disjointness of the two direction sets at each
member. For the inequality count the pairs passing both size tests
at each threshold. The \paired{joint.py}{joint calculation} bounds
one auxiliary variable by both counts at each $k$ and bounds the
left side by the sum of these variables.

\section{Using the degrees and the order together}\label{last15}

The first six calculations leave the interval $601\le m\le633$.
For the last one we add the following constraints. They retain
the association between the degree of a point and the number of
edges in its direction.

\subsection{Products at a single point}

Each rank count in a section is a sum of indicators. Multiply any
two linear forms in the section rank counts at $i$ and sum over $i$.
The result is linear in the $M_{xa,yb,c}$ of Section~\ref{pairs15},
by summing over $c$. A constant one can be represented by the empty
base in $\F_1$. In particular,
\[
 |\F_1|-|\F_2|-1=2\delta_i,\qquad
 |\F_1|+|\F_2|=m,\qquad
 \ind_{\{i\text{ a center}\}}=1-|\{A\in\F_1:|A|=14\}|.
\]
Also $N_a$ is the sum of the rank-$a$ count in $\F_1$ and the
rank-$(a-1)$ count in $\F_2$, and
\[
 2\Delta=\sum_a(15-2a)N_a-15.
\]
Thus even the terms in \eqref{center-edges} can be expressed
in this system. The number of paired bases of a given rank at
centers is also obtained by counting the marks that are centers
at that rank.

The \paired{products.py}{product calculation} uses selected pairs
of nonnegative forms. For example at each $i$,
\[
 (r_i-5)(m-1-2\deg(i))\ge0 .
\]
The other factors are the two center indicators (present or
absent), $m-l$, $h-m$, $2\Delta$, $2\Delta-2\delta_i$,
$2\Delta-10(15-N_{14})$, rank counts in the three disjoint states,
the slacks of the bounds on $N_3,N_4,N_{14}$, and the slacks of
\eqref{shadow15} in the four union-closed sections. For the local
rank bounds in $\F_1$ use fourteen points when $V-i$ is present
and thirteen otherwise. This last choice is valid since the union
of the members avoiding $i$ is then proper in $V-i$.

\subsection{The deficit term and the first position}

Retain the second term of \eqref{bit15} at every point. Since
$m b_i\ge2r_i\log 2$ and $\phi\log 2>28/25$, this adds at least
\begin{equation}\label{defterm}
 \frac{28}{25}\sum_i2\delta_i r_i
\end{equation}
to the left side of \eqref{jointbudget}. If $i$ is first,
$b_i=H_2(s_i/m)\ge2\deg(i)\log 2/m$ by concavity. This improves
\eqref{defterm} by another
\[
 \frac{28}{375}\sum_i 2\delta_i(\deg(i)-r_i),
\]
since $i$ is first with probability $1/15$.

At that first position $d=0$, and after allowing for the full
deficit term the gain remaining in \eqref{bit15} is exactly
$f(s_i/m)$, where
\begin{equation}\label{scalar15}
 f(x)=H_2(x^2)-\phi x H_2(x)
 \ge\frac3{2000}-\frac3{125}(x-1/2)
 \qquad(1/2\le x\le1).
\end{equation}
To see this, $f(1/2)>3/2000$, $f'(1/2)=\log 3-\phi\log 2>-3/125$
and $f''(1/2)=2\log 3-16/3+2\phi>0$. On $[1/2,3/5]$,
\[
 x(1-x)^2(1+x)^2 f'''(x)=\phi(2-x)(1+x)^2-4(1+x^2).
\]
The right side is concave and positive at both endpoints, so $f$
lies above its tangent at $1/2$. Above $3/5$ use $f\ge0$ from
\eqref{cl}. The \paired{check_values.py}{rational comparisons}
verify the endpoint estimates. Multiplying \eqref{scalar15} by
$m^2$ and averaging over the first point adds
\[
 \frac{27}{2000}m^2-\frac3{1875}m\sum_i s_i
\]
to the left side of \eqref{jointbudget}.

\subsection{Moving a point earlier}

In the proof of Lemma~\ref{entropy15}, $w=u_i-md$ counts the
omissions that cease to be forced when some of the other points
are still unread. For every real $a$,
\[
 2r_i w\le 2(s_i-w)w\le2aw+\tfrac12(s_i-a)^2 .
\]
The first inequality uses $w\le s_i-r_i$. The gap in the second is
$2(w-(s_i-a)/2)^2$. Consequently we may replace the loss
$h(L_1-L_t)$ in \eqref{jointbudget} by
\begin{equation}\label{order15}
 2a_t(L_1-L_t)+\frac1{30}\sum_i(s_i-a_t)^2 .
\end{equation}
The verifier uses either the original loss or \eqref{order15} with
$a_t=b-2v_t$ for
\[
 b\in\{300,308,316\},\qquad
 (v_2,\ldots,v_9)=(8,16,25,36,48,62,78,96).
\]
These choices only specify which valid inequalities to use.

A final contribution comes from the selected center--leaf pairs
$x,y$. If both points occur before the last $k$ positions and
$x$ precedes $y$, then the omission of $x$ forces that of $y$.
Thus at $y$ we have $md\ge s_x$ and, by \eqref{center-edges},
$2r_y md\ge(m+1)r_x\ge602r_x$. The selected leaves are distinct.
None is first on the event just considered, and none is in the
last $k$ positions. Averaging adds
\[
 602\,\frac{(15-k)(14-k)}{2\cdot15\cdot14}
 \sum_{x\text{ a center}}r_x
\]
inside the parentheses in \eqref{jointbudget}. We use
$3\le k\le9$ for each of the two output partitions. Together with
the four choices of loss these give the 56
\paired{gains.py}{additional entropy comparisons}.

\section{Seven interval certificates}\label{coverage}

\subsection{Rational bounds and integer arithmetic}

We explain the rounding in \eqref{jointbudget} and \eqref{div15}.
Reduce a positive rational argument by powers of two to
$1\le x\le2$. With $z=(x-1)/(x+1)$ use
\[
 0\le\log x-2\sum_{j=0}^{16}\frac{z^{2j+1}}{2j+1}
 \le\frac{2}{35\cdot3^{35}(1-1/9)} .
\]
At most 32 copies of the estimate for $\log2$ are needed.
The \paired{paired.py}{rational implementation} checks integers
$g(x)$ with $g(x)\le10^8\log x\le g(x)+2$ at every argument used.
Use the lower endpoint in the tangents of \eqref{div15}.

For the positive $m^2\log m$ term use the chord of $-\log x$
on $[1/h,1/l]$ evaluated at $1/m$, with upper endpoints for both
logarithms. After multiplication by $m^2$ this is linear in
$m^2,m$, which count ordered pairs and members. For the subtracted
$m\log m$ term use a lower bound on $\log l$. On the right of
\eqref{jointbudget} replace $\phi/2$ by $.80901699$.
On the left replace $(2-\phi)\log 2$ by
$.38196\,g(2)/10^8$. The exact sum being bounded inside the
parentheses is nonnegative, even if our lower bound for it is
negative. This justifies rounding the coefficient down also after
the changes of Section~\ref{last15}.

All variables can be placed in $[0,1]$. The probabilities already
lie there. A count of ordered pairs is at most $m^2$, so use
scale $S=10^6$ for $h\le929$ and $S=3\cdot10^6$ for $h=1415$.
A distinguished point introduces at most a factor of fifteen.
Where a combinatorial bound on the number of choices is smaller
we may use that instead. For example $R_{abc}$ is at most both
$15h^2$ and $15\binom{14}a\binom ac\binom{14-a}{b-c}$.
Each divergence summand in \eqref{div15} is at most $10S$ since
$P/M\le m$ for nonempty classes and $P,M\le S$.

Clear positive denominators. For linear inequalities $a_i(x)\le0$
and Gram matrices $G_j(x)\succeq0$ the certificate supplies
nonnegative integers $w_i$ and lists $\mathcal V_j$ of integer
vectors. The verifier expands
\begin{equation}\label{integer15}
 z_0+\sum_s z_s x_s
 =\sum_i w_i a_i(x)-\sum_j\sum_{v\in\mathcal V_j}
                 v^{\mathsf T}G_j(x)v-10^{40}m .
\end{equation}
Here $m=2+\sum_{a=3}^{14}\binom{15}a P_{(15)}(0,a,0)$.
The right side is at most $-10^{40}m$, and the left side is at
least $z_0+\sum_s\min(z_s,0)$. It follows that
\begin{equation}\label{integerbound}
 10^{40}m\le p,\qquad p=-z_0-\sum_s\min(z_s,0).
\end{equation}
In particular no sign assumption on a residual coefficient $z_s$
is needed. The same principle verifies a direct contradiction
by omitting the objective and obtaining a strictly positive lower
bound on the combination. The structural calculations use their
own integer scales and, where indicated in the linked proofs,
retain additional nonnegative terms in the combination.
Numerical optimization supplied the weights and directions.
The proof uses neither an optimality claim nor a solver tolerance.

\subsection{Coverage}

Each line of the table links to its exact integer output. There
are $7\,874$ Gram blocks in each line. Each entry $B$ is rounded
up so that $p/10^{40}<B$. The last two columns
count odd sizes newly excluded and those still possible, respectively.
The first calculation uses the joint counts through \eqref{tails15}.
Below 930 we start with the two output partitions and successively
add the section and direction constraints.
\begin{center}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Interval & Calculation & Linear rows & $B$ & Excluded & Left\\
\midrule
931--1415 & \paired{upper/replay.txt}{Upper interval} & 717291 & 0 & 243 & 165\\
601--929 & \paired{replay.txt}{Union counts} & 684648 & 840.265 & 45 & 120\\
601--839 & \paired{second/replay.txt}{Three sections} & 684996 & 782.708 & 29 & 91\\
601--783 & \paired{third/replay.txt}{Membership states} & 699588 & 729.826 & 26 & 65\\
601--733 & \paired{fourth/replay.txt}{Common directions} & 704022 & 682.508 & 24 & 41\\
601--681 & \paired{fifth/replay.txt}{Joint counts} & 717291 & 633.803 & 24 & 17\\
601--633 & \paired{sixth/replay.txt}{Degrees and edges} & 718897 & 501.968 & 17 & 0\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{points}]
If the theorem fails, choose and normalize the minimum of
Section~\ref{ground}. By Theorem~\ref{main} and
Lemma~\ref{structure} its size is one of the 408 odd numbers in
\eqref{range15}. From each interval $[l,h]$ discard only the
remaining odd integers $m$ in that interval with $10^{40}m>p$.
The first certificate gives a negative numerator, excluding the
entire upper interval. The next five leave successive odd ceilings
$839,781,729,681,633$. The endpoints 783 and 733 enlarge
two of the intervals checked. Thus seventeen sizes remain. On this
last interval \eqref{integerbound} gives
\[
 10^{40}m\le5019672650076743876521053608385014134768535
           <601\cdot10^{40}.
\]
This contradicts the lower endpoint. Thus the restricted minimum
does not exist. Identification of equal columns proves the assertion
for every counterexample.
\end{proof}

A \paired{strengthened/replay.txt}{second certificate} for
$601\le m\le633$ retains the ranks of both inputs in more of the
counts, compares consecutive positions and uses a second leaf
when present. It gives $p/10^{40}<417.283$ on that interval.
It shares the preceding reductions and is unnecessary for the proof.
Both final numerical comparisons are conditional on the indicated
interval.

\clearpage
\subsection{Reproducing the fifteen-point calculation}\label{replay15}

The table separates the inputs to the two theorems. Each identifier
links to the appropriate snapshot. The earlier checks can be reused
when verifying the new part of the argument.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Repository snapshot & Instructions\\
\midrule
Fourteen-point input & \repo{entropy/finite/fourteen}{\texttt{18258f3}} & Section~\ref{replay}\\
Exclusion through 520 members & \repo{research/finite521}{\texttt{18258f3}} & Section~\ref{replay}\\
Exclusion through 600 members & \stage{finite601}{\texttt{5bacb24}} & Section~\ref{replay-size}\\
Exclusion on fifteen points & \fifteen{research/fifteen}{\texttt{7ceeb46}} & Section~\ref{replay15}\\
\bottomrule
\end{tabular}
\end{center}

For the last row use commit
\texttt{7ceeb46451867e7c180c6c7b59b35041cdd374cb} of the Frankl
repository. Use Bash, Python 3.11 or later with assertions enabled,
and a C++20 compiler available as \texttt{g++}. Run the following
from the repository root.
\begin{verbatim}
set -eo pipefail
cd research/fifteen
sha256sum -c SHA256SUMS
python3 -IB verify.py --jobs 4 | diff -u replay.txt -
\end{verbatim}
The \proofnote{research/fifteen/verify.py}{driver} first checks
the triple classification, the four companion archives and the
eleven structural calculations. For the last two of these we
only need the counting inequalities. It regenerates the two lists
of six-point profiles, checks their digests, tests the formulas on
explicit families and checks the certificates. The
\proofnote{research/fifteen/replay.txt}{recorded output} counts
the surviving odd sizes by strict integer comparison. Omit
\verb|--jobs 4| to run sequentially. After checking the structural
reductions, one can verify just the seven certificates used in
the proof with the following command.
\begin{verbatim}
python3 -IB verify.py intervals --short
\end{verbatim}
This omits the second certificate for the final interval and
its extra tests.

For example, the check on $601\le m\le681$ gives
$p/10^{40}<633.803$. It discards $635,637,\ldots,681$ and keeps
$601,603,\ldots,633$. The program performs the strict comparison
with the integer $p$ in every case, including both endpoints.

The \fifteen{research/fifteen/reductions}{structural proofs} and
\fifteen{research/finite601/paired}{interval proofs} give the
remaining details of the generators. The calculation requires
no optimization software. It checks the arithmetic of the finite
systems and their coverage. The reductions from families to those
systems and the cited mathematical inputs are separate parts of
the proof.

\paragraph{AI disclosure.}
Christopher D. Long directed the research. OpenAI Codex assisted with
the mathematical arguments, computations, verification and writing.
The text was primarily AI-generated.

\end{document}